\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem 1}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[Non-degenerate finite points lift]{Non-degenerate finite points of a limit map lift to irrational right triangles with
finitely many perpendicular beams}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}
\begin{abstract}
In a right triangle with acute angle $\alpha$, the billiard trajectories leaving the leg opposite $\alpha$ perpendicularly form
countably many periodic strips, the \emph{beams}. Write $2\alpha/\pi = 1/(m + G)$, $m$ an integer, $G \in [0, 1)$. As $m \to
\infty$ the beams are governed by a piecewise isometry $T_G$, whose \emph{finite points} are the $G$ at which the leg falls into
finitely many cells. Finite partitions at irrational angles with boundedly many hits per beam accumulate only at finite points
(rational, with denominator divisible by $4$, below $\frac12$), their non-shrinking pairs of beams converging to the cells.
Conversely, every finite point $G^*$ satisfying an explicit non-degeneracy condition lifts to finite partitions for all large
$m$, one pair of beams per cell, at angles that are irrational unless they are exactly $\pi/(2(m + G^*))$. An explicit
second-order coefficient rules out the exception when it is nonzero, as it is on a continued-fraction class at every scale and
on two of the three known explicit families. Between the two directions lie degenerate points, non-degenerate points lifting only to $\pi/(2(m + G^*))$ (none is
known), and shrinking pairs of beams, as in the third family. An exact computation, not part of the proofs, finds that for at
most $L \le 17$ hits per beam the limits are exactly the finite points whose cells have at most $L$ hits.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with right-angle vertex $R$ and acute angle $\alpha$ at the vertex $O$, and let $L_1 = RA$ be
the leg opposite $O$. A billiard trajectory leaving $L_1$ perpendicularly is periodic for almost every starting point
\cite{CHK}, and the periodic ones come in open strips, so $L_1$ is covered, up to a null set, by the bases of countably many
maximal strips: the \emph{beams} of $L_1$. Write $n(\alpha) \in \{1, 2, \dots, \infty\}$ for their number
\cite[Def.~2.1]{BN}. If $n(\alpha) < \infty$, the beams pair up into \emph{fans} \cite[Prop.~3.2]{BN}: $L_1$ is tiled by
intervals, each the union of two beams that the return to $L_1$ exchanges by the reflection about the height whose trajectory
runs into an image of $R$; so $n(\alpha)$ is twice the number of fans.
When $\alpha/\pi$ is irrational, $n(\alpha) = \infty$ unless $\sigma := 4\cos^2\alpha$ is a unit of
$\Z[\sigma]$ \cite[Thm.~1.1]{BN}, and the companion note \cite{FPA} shows that finite partitions nevertheless occur, in
explicit families, near every angle $\pi/(2m)$:

\begin{theoremA}[{\cite[Thm.~A]{FPA}}]
Let $m \ge 2$ and $\varepsilon := \pi - 2m\alpha$. \textup{(F)} For every $J \ge 1$, the equation
\begin{equation}\label{eq:F}
(-1)^J \cos\alpha\,\sin\bigl((2J+1)m\alpha\bigr) = \sin\bigl((m-1)\alpha\bigr)
\end{equation}
has exactly one root with $0 < \varepsilon < \pi/(2mJ+1)$; there $\alpha/\pi \notin \Q$ and $n(\alpha) = 2J$, the leg being
tiled by $J$ fans on which every step has size $m$. \textup{(ST)} For every $j \ge 1$ with $m \ge \max(2, j + 1)$, the
equation
\begin{equation}\label{eq:ST}
2\cos\alpha\,\sin(j\alpha)\,\sin\bigl((2m-j+1)\alpha\bigr) + \sin^2\alpha - 2\sin^2(j\alpha) = 0
\end{equation}
has exactly one root in
$(\pi/(2m+1), \pi/(2m))$; there $\alpha/\pi \notin \Q$ and $n(\alpha) = 2j$, the leg being tiled by $j$ fans.
\end{theoremA}
When $m \ge 2j - 1$, every trajectory on the $i$-th fan of (ST) from the top takes the steps $(m, m-1, \dots, m-2i+2, m-2i+2,
\dots, m-1, m)$; for smaller $m$ the lower fans return sooner \cite{FPA}.

A third family has four beams \cite[Prop.~4.6]{FPA}. This paper asks where such partitions come from when $m$ is large.
At an irrational angle the unfolding of $T$ is a translation surface of infinite genus \cite{Val09}, outside the reach of the
renormalization available for compact translation surfaces, and a finite partition is a direction in which the part of that surface
swept from $L_1$ is completely periodic, a union of finitely many cylinders. By \cite[Thm.~1.1]{BN} this forces an arithmetic
condition on $\alpha$, so such directions are exceptional; the question is which irrational angles carry one, and how they are
organised. In large panels this paper answers the second question up to a gap: an irrational finite partition with boundedly many
hits per beam can occur only near a finite point of the limit map $T_G$ introduced below, and near every non-degenerate finite
point one occurs in every large panel (Theorem~1). So, as $m \to \infty$, these exceptional angles are organised by the finite
points of a single piecewise isometry, and the known finite points give, at every scale, infinitely many completely periodic
directions at computable algebraic angles.
Write
\[ \frac{2\alpha}{\pi} = \frac{1}{m + G}, \qquad m = \Bigl\lfloor \frac{\pi}{2\alpha} \Bigr\rfloor \ge 1,\quad G \in [0, 1), \]
and call $m$ the \emph{panel} of $\alpha$; the angles of Theorem~A have $G \in (0, \frac12)$.

Inside a panel a beam is described by the sequence of side steps of its trajectory in an unfolded polygon $P$
(Section~\ref{sec:setting}, \cite[\S3]{FPA}), each step of size $m + \delta$ with $\delta \in \Z$. As $m \to \infty$ with $G$ fixed the
triangle flattens, but the step recursion has a limit in which only the integers $\delta$ and the parameter
$e := 2G$ survive (Section~\ref{sec:calculus}). This limit is the map $T_G$ of $\Z \times \R$,
\[ T_G(\mu, y) = (\mu', y'), \qquad \mu' = \mu + \sgn y, \qquad y' = y - 2\mu' G - 2n, \]
with \emph{level} $\mu$, where $n \in \Z$ is chosen so that $y' + y \in [-1, 1)$ and $\sgn 0 := -1$, which the companion paper \cite{TGI} studies on its own. A launch is
the point $(0, s/2)$, $s \in (0, 1)$; its orbit \emph{folds} when it reaches the set where $T_G$ acts as the reversing
involution $\iota(\mu, y) = (-\mu - \sgn y, y)$, and this corresponds to the perpendicular hit that closes a beam. A
\emph{cell} is a maximal interval of launches whose orbits follow the same itinerary up to the fold, and $G$ is a
\emph{finite point} of $T_G$ if finitely many cells cover $(0, 1)$ up to a finite set. Proposition~\ref{prop:K} and
Lemma~\ref{lem:reduction} say that along a fixed sequence of steps the constraints of the billiard tend to those of $T_G$ as
$\alpha \to 0$, so a fan of fixed shape tends to a cell, and a beam closes exactly when its $T_G$-orbit folds.

Our result describes finite partitions in large panels by this limit, in both directions up to a gap. A finite point is \emph{non-degenerate}
(Definition~\ref{def:nondeg}) if, roughly, all junctions between neighbouring cells but one are single vertex grazes, and one
cell has a transversal coincidence of an $A$-graze and an $O$-graze at its ends, while every other constraint is strict or, where
tight, becomes strict at order $\alpha^2$; $e_2$ is the second-order coefficient of the lifted parameter (Theorem~\ref{thm:L}).
The first-order conditions are conditions on $T_G$ alone; the second-order clause and $e_2$ come from the expansion of the billiard
in $\alpha^2$ (Section~\ref{sec:calculus}). With $\xi := 1/(2G)$, the \emph{scale} $K \ge -1$ of the parameter line is
$(K+1)(K+2) < \xi < (K+2)(K+3)$, its \emph{bottom strip} is $(K+2)(K+3) - 1 < \xi < (K+2)(K+3)$, and a cell \emph{stays at
scale $K$} if its orbit stays at levels $|\mu| \le K + 2$ \cite{TGIII}.

\begin{theoremB}
\begin{enumerate}
\item \textup{(Lift; Theorem~\ref{thm:L}, Propositions~\ref{prop:Leff} and~\ref{prop:Lirr}.)} Let $G^*$ be a non-degenerate
finite point of $T_G$. Then there is an $M$, computable from $G^*$ in rational arithmetic, such that in every
panel $m \ge M$ there is an angle $\alpha(m)$ with $n(\alpha(m)) < \infty$ and one fan for each cell of
$T_G$ at $G^*$ (so $n(\alpha(m))$ is twice the number of cells); along these angles $G = G^* + \kappa/m^2 + O(m^{-3})$, $\kappa = \pi^2e_2/8$.
Either $\alpha(m)/\pi \notin \Q$ for every large $m$, or $\alpha(m) = \pi/(2(m + G^*))$ for every large $m$. If $e_2 \ne 0$,
the first case holds, from a second computable threshold on.
\item \textup{(Every point of the class lifts; Theorem~\ref{thm:striplift}.)} For every $K \ge -1$, the finite points of $T_G$ on
the bottom strip of scale $K$ all of whose cells stay at scale $K$, which \cite[Thm.~1]{TGIII} classifies by an explicit
continued-fraction rule \eqref{eq:rule} \textup{(}Section~\ref{sec:striplift}\textup{)}, are non-degenerate with $e_2 \ne 0$, so
\textup{(1)} applies to each of them.
\item \textup{(Converse; Theorem~\ref{thm:conv}.)} Let $\alpha_j/\pi \notin \Q$ in panels $m_j \to \infty$ have $n(\alpha_j) <
\infty$, with every beam meeting $L_1$ at most $L$ times. Then every accumulation point $G^*$ of $G_j = \pi/(2\alpha_j) - m_j$
is a finite point of $T_G$, hence \cite[Thm.~1]{TGI} rational with denominator divisible by $4$ and below $\frac12$, and the
fans that do not shrink converge to its cells, with the same itineraries.
\end{enumerate}
\end{theoremB}

So, up to degenerate points and non-degenerate points whose lifted angles are exactly $\pi/(2(m + G^*))$ (such a point has
$e_2 = 0$, and none is known), the finite points of $T_G$ whose cells have at most $L$ hits are
exactly the large-$m$ limits of finite partitions at irrational angles with at most $L$ hits per beam
(Corollary~\ref{cor:conv}); in particular the necessary conditions of \cite[Thm.~1]{TGI} on finite points of $T_G$ transfer
verbatim to bounded-hit limits in large panels, and the class that \cite[Thm.~1]{TGIII} characterises lifts. Near an irrational $G$, a $G$ whose denominator is not divisible by $4$, or a $G \in
(\frac12, 1)$, finite partitions in large panels need beams with unboundedly many hits. The $T_G$ side, its cells, the class
and its characterisation, rationality and $4 \mid q$, is in \cite{TGI} and \cite{TGIII}; what is proved here is the passage between $T_G$ and
the billiard: the limit calculus (Section~\ref{sec:calculus}), the lift with its threshold and the irrationality of the lifted
angles (Section~\ref{sec:lift}), non-degeneracy and $e_2 \ne 0$ on the class (Section~\ref{sec:striplift}) and the converse
(Section~\ref{sec:conv}). Through Theorem~1 what is known about the finite points of the piecewise isometry $T_G$ becomes
an existence theorem for irrational billiards, and conversely its necessary conditions constrain the billiard: finite
partitions with boundedly many hits per beam accumulate only at finite points (Theorem~\ref{thm:conv}).

The families of Theorem~A hold in every panel, not only for large $m$, and they show three behaviours of the
correspondence. The root of \eqref{eq:ST} converges to $G = \frac12 - 1/(4j)$ \cite[Rem.~4.5(a)]{FPA}, for $j \ge 2$ a point
of the class of Theorem~1(2) (its one-digit row at scale $K = -1$, Section~\ref{sec:striplift}), and the $j$ fans of (ST),
with $2, 6, \dots, 4j - 2$ hits, match its $j$ cells; Theorem~1(1) applied to it gives back the root of \eqref{eq:ST}
(Corollary~\ref{cor:STlift}). The roots of \eqref{eq:F} converge to $G = 1/(2J(J+1))$, i.e.\ $\xi =
J(J+1)$, the corners between consecutive scales; these are the right ends of the open bottom strips, so they are not in the
class of Theorem~1(2), but they are finite points of $T_G$ with the same cells as (F), they
are non-degenerate with $e_2 = (2J+1)^2/(12J^2(J+1)^2)$, and Theorem~1(1) applied to them gives back the roots of (F)
(Corollary~\ref{cor:cornerslift}). The
four-beam family of \cite[Prop.~4.6]{FPA} converges to the corner $\frac14$ with one fan shrinking to a point, so it lies in
the gap that Theorem~1 leaves (Section~\ref{sec:conv}). Theorem~1(1) holds only from a threshold $M$ on, which
Proposition~\ref{prop:Leff} computes point by point, and no threshold uniform on the class is known (Section~\ref{sec:open}).

Limits at a small-angle corner have been used before. Vorobets, Gal'perin and Stepin \cite[\S\S9--10]{VGS92} compute a limiting
density of obtuse triangles carrying isolated periodic paths as both acute angles tend to $0$. Hooper and Schwartz \cite[Thm.~1.7]{HS09}
obtain an explicit limit of rescaled orbit tiles near a fixed Veech isosceles triangle; here the panel centres $\alpha = \pi/(2m)$
are Veech right triangles, and the limit moves with the panel. Independently, Duncan \cite{Dun26} takes a limit of fans at the
flat corner of obtuse triangles, in similar panel coordinates, and tests which limiting itineraries persist in finite triangles;
his orbits are stable, so persistence is an open condition, whereas the lift here glues one tight coincidence.

\subsection*{The idea}
A finite partition is a tiling of $L_1$ by fans, each symmetric about the height whose trajectory runs into an image of the
right-angle vertex \cite[Prop.~3.2]{BN}, and in the polygon $P$ of \cite{FPA} a fan is a palindromic sequence of side steps
(Section~\ref{sec:setting}). Every constraint of a fixed step sequence is affine in the launch height with
coefficients analytic in $(e, \alpha^2)$, and at $\alpha = 0$ they are the constraints of $T_G$. A non-degenerate finite
point is then glued at its one transversal coincidence by the implicit function theorem, and every other constraint is strict
and stays so for small $\alpha$. Unless the glued parameter is constant, equal to $G^*$, the lifted angles are irrational, because a
rational angle near the lift but not at $G = G^*$ would have a denominator too large for the degree that Lemma~\ref{lem:parity} allows. Conversely, a chord of $P$ with small
moment sweeps almost exactly half a turn, so a beam with few hits takes steps $m + \delta$ with $\delta$ bounded; a sequence
of partitions with boundedly many hits therefore runs through finitely many shape lists, and its constraints converge to
those of $T_G$.

\subsection*{Organisation}
Section~\ref{sec:setting} recalls the polygon $P$, its step calculus and the parity lemma from \cite{FPA}.
Section~\ref{sec:calculus} takes the step calculus to its limit, identifies it with $T_G$ and takes the family (F) to the
limit; Section~\ref{sec:lift} proves the lifting theorem, Section~\ref{sec:striplift} applies it to the class
\eqref{eq:rule}, and Section~\ref{sec:conv} proves the converse. Section~\ref{sec:near} reports what we have measured near
finite points of $T_G$, and Section~\ref{sec:open} lists open problems. Appendix~\ref{app:Leff} proves
Proposition~\ref{prop:Leff}. Every theorem, proposition, lemma and corollary is proved by hand. The computations are not part of
the proofs: those marked \emph{exact computation} are done in rational arithmetic by deposited programs, described in
Appendix~\ref{app:computer}, and the rest are floating-point measurements.

\subsection*{What is used from the companion papers}
Everything about $T_G$ itself, its cells, its finite points and their classification, is in \cite{TGI}, \cite{TGII} and
\cite{TGIII}. This paper uses the following statements from \cite{TGI} and \cite{TGIII}, and none from \cite{TGII} (cited once, for
orientation, in Section~\ref{sec:striplift}):
\begin{itemize}
\item \cite[\S2]{TGI}: the leg, the fold, cells and finite points (Section~\ref{sec:calculus});
\item \cite[Lemma~2.5]{TGI}: the dictionary between the limit calculus and $T_G$ (Proposition~\ref{prop:K}), on which every
passage between the billiard and $T_G$ rests;
\item \cite[Prop.~0]{TGI}, parts (iii) and (iv): every cut is a line $s = Ae + C$ with $A, C \in \Z$, and the step word of every
cell is a palindrome (Sections~\ref{sec:lift} and~\ref{sec:conv});
\item \cite[Thm.~1]{TGI}: a finite point is rational, with denominator divisible by $4$, and below $\frac12$
(Theorem~1(3), Sections~\ref{sec:striplift} and~\ref{sec:conv});
\item \cite[Thm.~1]{TGIII}: the class \eqref{eq:rule} of finite points on the bottom strips (Theorem~1(2));
\item \cite[Lemma~3.5]{TGIII}: the cells at a point of the class, and \cite[Thm.~2 and Rem.~3.2]{TGIII}: the class at scale $-1$ in
the coordinate $\vartheta$ (Section~\ref{sec:striplift});
\item \cite[Prop.~3.3]{TGIII}: the $J$ cells at the corner $\xi = J(J+1)$ (Corollary~\ref{cor:cornerslift}).
\end{itemize}

\section{The setting}\label{sec:setting}

We use the setting of \cite[\S\S2--3]{FPA} and recall what we need, without proofs; Lemma~\ref{lem:degree} and the two lemmas of the last
subsection are new and are proved here. Place $R = 0$, $A = i$, $O = -\cot\alpha$,
so that $L_1 = [0, i]$, and put $u := e^{2i\alpha}$ and $\sigma := 4\cos^2\alpha$. Let $\Gamma$ be the group of affine
isometries of $\mathbb{C}$ generated by the reflections in the side lines of $T$, $r_{L_1}(z) = -\bar z$, $r_{L_2}(z) = \bar
z$, $r_H(z) = u \bar z + i(1 + u)$.

\begin{lemma}[{Parity, \cite[Lemma~3.4]{FPA}}]\label{lem:parity}
Let $w$ be a word in $r_{L_1}, r_{L_2}, r_H$, and let $\#_2(w)$ be the number of letters $r_{L_2}$. Then
$\operatorname{Im} w(A) = f_w(\sigma)$ and $\operatorname{Im} w(O) = \sigma g_w(\sigma)$ with polynomials $f_w, g_w \in \Z[X]$ and
$f_w(0) = (-1)^{\#_2(w)}$. Consequently, if an image of $A$ and an image of $O$ under $\Gamma$ have the same height, then
$\sigma$ is a unit of $\Z[\sigma]$.
\end{lemma}

\begin{lemma}[Degrees]\label{lem:degree}
If the word $w$ has $h$ letters $r_H$, then $\deg f_w \le h$ and $\deg g_w \le h - 1$ \textup{(}$g_w = 0$ if $h = 0$\textup{)}.
\end{lemma}

\begin{proof}
Write a point as $z = X\cot\alpha + iY$, so that $A = (0, 1)$ and $O = (-1, 0)$. The reflections $r_{L_1}$ and $r_{L_2}$ change
the sign of $X$, resp.\ $Y$, and since $\sin 2\alpha\cot\alpha = \sigma/2$, $\cos 2\alpha = \sigma/2 - 1$ and $2\sin^2\alpha =
2 - \sigma/2$, $r_H$ acts by
\[ X' = \bigl(\tfrac\sigma2 - 1\bigr)X + \bigl(2 - \tfrac\sigma2\bigr)(Y - 1), \qquad Y' = \tfrac\sigma2 X - \bigl(\tfrac\sigma2 -
1\bigr)Y + \tfrac\sigma2. \]
So the coordinates of $w(A)$ and $w(O)$ are polynomials in $\sigma$, with coefficients in $\Z[\frac12]$, of degree at most $h$.
As $\operatorname{Im} w(A) = f_w(\sigma)$ and $\operatorname{Im} w(O) = \sigma g_w(\sigma)$ for every $\alpha$, these are the
polynomials of Lemma~\ref{lem:parity}; so $\deg f_w \le h$, and $\sigma g_w(\sigma)$ has degree at most $h$, i.e.\ $\deg g_w \le
h - 1$ (and $g_w = 0$ if $h = 0$, since $O$ then stays at height $0$).
\end{proof}

\emph{The polygon $P$} \cite[\S3]{FPA}. Unfold $T$ only across $H$ and $L_2$. Put $O$ at the origin with $L_2$ along the positive real axis; then the copies $T_j$
of $T$ fill the sectors $[j\alpha, (j+1)\alpha]$ of the universal cover of $\mathbb{C} \setminus \{0\}$. Put $r :=
\cot\alpha$, let $n_k$ be the unit vector at angle $\varphi_k := 2k\alpha$ and $\tau_k$ the vector $n_k$ turned by $+\pi/2$.
The images of $R$ are the points $R_k = r n_k$, and since $L_1 \perp L_2$, the images of $L_1$ are the segments
\[ S_k := \{ R_k + t \tau_k : |t| \le 1 \}, \qquad k \in \Z, \]
tangent at $R_k$ to the circle of radius $r$ (note $r \tan\alpha = 1$); $S_k$ is the union of the copies of $L_1$ in
$T_{2k-1}$ ($t < 0$) and $T_{2k}$ ($t > 0$), and the endpoints $t = \pm1$ are images of $A$. The union of the $T_j$ is a
locally convex polygon $P$ on the cover, circumscribed about the circle, with sides $S_k$ (Figure~\ref{fig:P}, from \cite[Fig.~1]{FPA}). Billiards in $T$ that reflect off
$H$ and $L_2$ only are straight lines in $P$, so a trajectory of $T$ leaving $L_1$ at height $s$ is the billiard trajectory
of $P$ leaving the point $R_0 + s\tau_0 = (r, s)$ of $S_0$ in the direction $\pi$. It returns perpendicularly to $L_1$
exactly when it hits some side $S_j$ perpendicularly, at an offset $t$ with $0 < |t| < 1$, and then at the height $|t|$.
In $P$ the only singular points are the images of $A$ (the vertices $t = \pm1$) and the centre $O$; a hit at $t = 0$ is a hit
on an image of $R$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.52\textwidth]{fig_P.pdf}
\caption{The polygon $P$ in panel $m = 3$ (here $G \approx 0.21$), as in \cite[Fig.~1]{FPA}. The copies $T_j$ of $T$ fill the
sectors at $O$, and the sides $S_k$, each made of two copies of $L_1$, are tangent to the circle of radius $r = \cot\alpha$. $P$
lives on the universal cover: the dashed side $S_6$ is on the next sheet, near $S_0$. The trajectory leaving $L_1$ in the direction
$\pi$ at height $s$ hits $S_3$, then $S_6$ perpendicularly, so it returns to $L_1$ perpendicularly. The moment $p$ of a chord is
its signed distance from $O$; for the first chord $p = s$. At the first hit, on $S_3$, the offset $t$ is measured from the tangent
point $R_3$ and the incidence $\psi$ from the outward normal (Lemma~\ref{lem:reflect}).}
\label{fig:P}
\end{figure}

Along a straight segment with unit direction $e^{i\theta}$ through a point $X$, the \emph{moment} $p := X \times e^{i\theta}$
is constant; $p > 0$ exactly when the polar angle increases along the segment. At a hit on $S_k$ write the direction of
travel as $\theta = \varphi_k + \psi$; the hit comes from inside when $\cos\psi > 0$, and is perpendicular when $\psi = 0$.

\begin{lemma}[{One reflection, \cite[Lemma~3.1]{FPA}}]\label{lem:reflect}
A hit on $S_k$ at offset $t$ with incidence $\psi$ and incoming moment $p$ leaves with direction $\varphi_k + \pi - \psi$
and moment $p'$, where
\[ p' = -p + 2r\sin\psi, \qquad t = \frac{p' - p}{2\cos\psi}. \]
If the next hit is on $S_{k'}$ with incidence $\psi'$, then $\psi + \psi' \equiv \pi - 2(k' - k)\alpha \pmod{2\pi}$.
\end{lemma}

\begin{lemma}[{Chord lemma, \cite[Lemma~3.2]{FPA}}]\label{lem:chord}
Let $X \in S_k$ with $|t_X| < 1$, leaving with direction $\theta'$ and moment $p' \ne 0$. Let $1 \le \Delta \le m$, where
$\alpha < \pi/(2m)$, and put $k' := k + \Delta\,\sgn p'$, $\psi' := \theta' - \varphi_{k'}$. If $\cos\psi' > 0$ and the line
meets the line of $S_{k'}$ at an offset $|t'| < 1$, then the next hit is on $S_{k'}$, at offset $t'$.
\end{lemma}

So a trajectory is determined by its sequence of signed side steps $\Delta_\nu := k_\nu - k_{\nu-1}$ ($k_0 = 0$), and
along it, with $\psi_0 := 0$ and $p_0 := s$ (the moment of the launch),
\begin{equation}\label{eq:recursion}
\psi_\nu + \psi_{\nu-1} \equiv \pi - 2\Delta_\nu\alpha, \qquad p_\nu = -p_{\nu-1} + 2r\sin\psi_\nu, \qquad
t_\nu = \frac{p_\nu - p_{\nu-1}}{2\cos\psi_\nu},
\end{equation}
where $p_\nu$ is the moment after the $\nu$-th hit. Each $p_\nu$ and each $t_\nu$ is affine in $s$ with slope $\pm1$, resp.\
$\pm 1/\cos\psi_\nu$. The sequence of steps is realised on an interval of launch heights as long as, at every hit,
$\cos\psi_\nu > 0$, $|t_\nu| < 1$, and the step taken has the sign of $p_{\nu-1}$; the interval ends where one of these
constraints becomes tight, at a graze of $A$ ($|t_\nu| = 1$) or of $O$ ($p_\nu = 0$).

\begin{lemma}[{Time reversal, \cite[Lemma~3.3]{FPA}}]\label{lem:reversal}
Suppose a step sequence $\Delta_1, \dots, \Delta_n$, $n$ even, has palindromic incidences, $\psi_\nu = \psi_{n - \nu}$ for
$0 \le \nu \le n$ \textup{(}so $\psi_n = 0$: the last hit is perpendicular\textup{)}. Then $c := p_{n-1}(s) + s$ is independent of $s$,
the last hit returns at offset $t_n = -p_{n-1}(s) = s - c$, $p_{n-1-\nu}(c - s) = p_\nu(s)$ for $0 \le \nu \le n - 1$, and
$t_{n - \nu}(c - s) = -t_\nu(s)$ for $1 \le \nu \le n-1$.
In particular the sequence is realised on an interval symmetric about $c/2$ as soon as the constraints of the hits
$\nu \le n/2$ and $0 < |s - c| < 1$ hold on it.
\end{lemma}

\subsection*{Over-steps and step offsets}
Two facts about $P$ are new here. The first extends Lemma~\ref{lem:chord} by one step; the lift (Section~\ref{sec:lift}) and
the converse (Section~\ref{sec:conv}) use it. The second, used only by the converse, says that a chord of small moment takes a
step close to $m$.

\begin{lemma}[Chord lemma with over-steps]\label{rem:overstep}
Lemma~\ref{lem:chord} holds for $1 \le \Delta \le m + 1$, provided $m \ge 2$ when $\Delta = m + 1$.
\end{lemma}

\begin{proof}
First, $(\Delta + 1)\alpha < \pi$: as $\alpha < \pi/(2m)$, this holds for $\Delta \le m$, and for $\Delta = m + 1$ when $m \ge 2$.
By symmetry let $\sgn p' = +1$, so $k' = k + \Delta$. Let $W$ be the sector of polar angles $[\varphi_k - \alpha, \varphi_{k'} +
\alpha]$ on the cover; its width $2(\Delta + 1)\alpha$ is less than $2\pi$, so it projects injectively to the plane. Let $\ell_j$
be the line of $S_j$, $n_j \cdot z = r$, and $C := \{z : n_j \cdot z < r,\ k \le j \le k'\}$, a convex set. Over $W$, $C$ coincides
with the interior of $P$: a ray from $O$ at an angle $\theta \in [\varphi_j - \alpha, \varphi_j + \alpha]$ leaves $P$ through $S_j$,
at distance $r/\cos(\theta - \varphi_j)$, and meets any other $\ell_i$, $k \le i \le k'$, if at all, at distance $r/\cos\beta$, where
$\beta$ is the angle in the plane between $\theta$ and $\varphi_i$, the smaller of $|\theta - \varphi_i|$ and $2\pi - |\theta -
\varphi_i|$. Both are at least $|\theta - \varphi_j|$: the first as $\varphi_j$ is the nearest of the $\varphi_i$ to $\theta$, the
second as $|\theta - \varphi_i| + |\theta - \varphi_j| \le 2(\Delta + 1)\alpha < 2\pi$. Equality holds only at the ends $\theta =
\varphi_j \pm \alpha$.
(This uses no bound on the span $2\Delta\alpha$ of the normals, which exceeds $\pi$ for some over-steps.) In particular $X$, an
interior point of $S_k$, lies on $\ell_k$ and strictly inside every other $\ell_j$, $k < j \le k'$.

For $\ell_{k'}$ this is also a computation: with $X = rn_k + t_X\tau_k$, $n_{k'} \cdot X - r = 2\sin\Delta\alpha\,(t_X\cos\Delta\alpha -
r\sin\Delta\alpha)$, where $\sin\Delta\alpha > 0$, and $t_X\cos\Delta\alpha - r\sin\Delta\alpha < |\cos\Delta\alpha| -
r\sin\Delta\alpha$ unless $\cos\Delta\alpha = 0$, when it is $-r$. Since $r = \cot\alpha$, the right side is $-\sin((\Delta -
1)\alpha)/\sin\alpha \le 0$ if $\cos\Delta\alpha > 0$, and $-\sin((\Delta + 1)\alpha)/\sin\alpha < 0$ if $\cos\Delta\alpha < 0$.

As $\cos\psi' > 0$, the line from $X$ in the direction $\theta'$ meets $\ell_{k'}$ at a point $Y$ ahead of $X$, and $|t'| < 1$ puts
$Y$ in $S_{k'}$. The chord leaves $S_k$ into $P$, so its points near $X$ are strictly inside $\ell_k$; so the open segment $XY$ is
strictly inside $\ell_k$ and $\ell_{k'}$, and inside the other $\ell_j$ since $X$ is strictly inside them and $Y$, an interior
point of $S_{k'}$, is too, by the first paragraph applied to $S_{k'}$; so it lies in $C$.
As
$p' \ne 0$ the line misses $O$, so along $XY$ the polar angle increases monotonically, by less than $\pi$, from $\theta_X \in
(\varphi_k - \alpha, \varphi_k + \alpha)$. The angle of $Y$ is that of a point of $S_{k'}$, so it lies in $[\varphi_{k'} - \alpha,
\varphi_{k'} + \alpha] + 2\pi n$ for some $n \in \Z$. For $n \le -1$ that interval lies below $\varphi_k - \alpha$, because
$(\Delta + 1)\alpha < \pi$, and for $n \ge 1$ above $\varphi_k + \alpha + \pi$; so $n = 0$, and the lift of $XY$ stays in $W$.
Over $W$, $C$ is the interior of $P$; so the chord meets no side before $Y$, and the next hit is on $S_{k'}$, at offset $t'$.
\end{proof}

\begin{lemma}[Step offsets]\label{lem:offsets}
In panel $m$, let a chord of $P$ leave $X \in S_k$, $|t_X| < 1$, with moment $p$, $0 < |p| < \rho := (r^2 - 1)/\sqrt{r^2 + 1}$,
$r = \cot\alpha$, and hit $S_{k'}$. Then $\Delta := k' - k = \sgn(p)(m + \delta)$ with
\[ G - 1 - \frac{\arcsin(|p|\tan\alpha)}{\alpha} < \delta < G + 1. \]
Along every trajectory leaving $L_1$, $|p_\nu| < 2\nu + 1$. In particular, if $\alpha \le \pi/4$ and $\rho > 2L - 1$, every step
of a beam with at most $L$ hits has $\delta \in [-4L, 1]$.
\end{lemma}

\begin{proof}
\emph{Moment bound.} By Lemma~\ref{lem:reflect}, $p_\nu - p_{\nu-1} = 2t_\nu\cos\psi_\nu$, so $|p_\nu - p_{\nu-1}| < 2$, and $p_0
= s < 1$.

\emph{The foot of the perpendicular lies inside the chord.} Write $X = rn_k + t\tau_k$ and let $d$ be the outgoing direction,
with outgoing incidence $\psi$, $\cos\psi > 0$, so that $n_k \cdot d = -\cos\psi$, $\tau_k \cdot d = \sin\psi$ and $p = r\sin\psi
+ t\cos\psi$. If $X \cdot d \ge 0$, then $\tan|\psi| \ge r/|t| > r$, whence $|p| \ge r|\sin\psi| - \cos\psi > (r^2 -
1)/\sqrt{1 + r^2}$, against the hypothesis. So $X \cdot d < 0$, and by reversing the chord $Y \cdot d > 0$ at its end $Y$. Hence
the foot $F$ of the perpendicular from $O$ lies strictly inside $XY$.

\emph{Sweep.} Along a line of moment $p$ the polar angle is monotone, in the sense of $\sgn p$, and from $X$ through $F$ to $Y$
it moves by $\arccos(|p|/|X|) + \arccos(|p|/|Y|) \in [\pi - 2\arcsin(|p|/r), \pi)$, as $|X|, |Y| \ge r$.

\emph{Windows.} A point $R_k + t\tau_k$ of $S_k$ has polar angle $\varphi_k + \arctan(t/r) \in (\varphi_k - \alpha, \varphi_k +
\alpha)$, as $\arctan(1/r) = \alpha$. So $2|\Delta|\alpha$ lies strictly between the sweep minus $2\alpha$ and the sweep plus
$2\alpha$. The sweep exceeds $2\alpha$, since $|p|/r < \rho/r = \cos 2\alpha/\cos\alpha < \cos\alpha$ gives $\pi -
2\arcsin(|p|/r) > 2\alpha$; so $\sgn\Delta = \sgn p$, and $|\Delta| \in (m + G - 1 - \arcsin(|p|/r)/\alpha, m + G + 1)$, as
$\pi/(2\alpha) = m + G$. Finally $|p|/r = |p|\tan\alpha$.

\emph{Beams with at most $L$ hits.} The step at hit $\nu \le L$ leaves with moment $p_{\nu-1}$, $0 < |p_{\nu-1}| < 2L - 1 < \rho$,
so $\delta < G + 1 < 2$, and, with $\arcsin x \le \pi x/2$ ($0 \le x \le 1$; here $x = |p|\tan\alpha < \rho/r < 1$) and $\tan\alpha
\le 4\alpha/\pi$, $\delta > -1 - 2|p| > -4L$.
\end{proof}

\section{\texorpdfstring{The limit calculus and $T_G$}{The limit calculus and T\_G}}\label{sec:calculus}

We recall the objects of \cite{TGI} that we use. The map $T_G$ is as in the introduction; its \emph{leg} is the set of
launches $(0, s/2)$, $s \in (0, 1)$, and its \emph{fold} the set of $X$ with $T_G(X) = \iota(X)$, $\iota(\mu, y) := (-\mu -
\sgn y, y)$. The \emph{itinerary} of a launch is its sequence $(\sgn y_\nu, n_\nu)$ up to the first visit to the fold, cells
and finite points are as in the introduction \cite[\S2]{TGI}.

\emph{The fan calculus.}
Return to the polygon $P$ in panel $m$, $\alpha \in (\pi/(2m+2), \pi/(2m))$, and put $\varepsilon := \pi - 2m\alpha \in
(0, 2\alpha)$; then $G = 1/x - m = \varepsilon/(2\alpha)$ exactly. Write every step as $\Delta =
\pm(m + \delta)$, $\delta \in \Z$. Then $2\Delta\alpha = \pm(\pi - \varepsilon + 2\delta\alpha)$, so by \eqref{eq:recursion}
every incidence has the form
\[ \psi = k_0\pi + k_1\varepsilon + k_2\alpha, \qquad k_0, k_1, k_2 \in \Z, \]
and a step of sign $g = \pm 1$ and offset $\delta$ acts by $k_0' = 1 - g - k_0$, $k_1' = -k_1 + g$, $k_2' = -k_2 - 2g\delta$;
so $k_0$ and $k_2$ stay even. Put $e := \varepsilon/\alpha = 2G$. At $\alpha = 0$ the recursion \eqref{eq:recursion}
becomes the following (Lemma~\ref{lem:reduction} below).

\begin{definition}[The limit calculus]\label{def:calc}
Let $e \in (0, 2)$. A state is $(k_1, k_2, p) \in \Z \times 2\Z \times \R$; the launch is $(0, 0, s)$. From $(k_1, k_2, p)$
with $p \ne 0$ put $g := \sgn p$, $k_1' := -k_1 + g$, and let $\delta \in \Z$ be the integer for which
\[ t' := -p + k_1' e + k_2' \in (-1, 1), \qquad k_2' := -k_2 - 2g\delta; \]
the next state is $(k_1', k_2', p')$ with $p' := -p + 2(k_1' e + k_2')$, so that $t' = (p' - p)/2$. The trajectory
\emph{closes} at the first hit with $k_1 = k_2 = 0$ (a perpendicular hit). Cells and finite points are defined as for $T_G$
(above), with the step sequence $(g, \delta)$ as the itinerary.
\end{definition}

\begin{lemma}[Reduction]\label{lem:reduction}
Fix a step sequence all of whose steps are $\pm(m + \delta)$, $\delta \in \Z$. In panel $m$, each constraint of
Section~\ref{sec:setting} that realises it is affine in the launch height $s$, with coefficients analytic in $(e, \alpha^2)$
near $\alpha = 0$; at $\alpha = 0$ it is the corresponding constraint of the limit calculus.
\end{lemma}

\begin{proof}
Affinity in $s$ is the remark after \eqref{eq:recursion}. Since $k_0$ is even and $\varepsilon = e\alpha$, $\sin\psi =
\sin\bigl((k_1 e + k_2)\alpha\bigr)$ and $\cos\psi = \cos\bigl((k_1 e + k_2)\alpha\bigr)$, so $2\cot\alpha\,\sin\psi$ and
$\cos\psi$ are even analytic functions of $\alpha$, analytic in $e$, with values $2(k_1 e + k_2)$ and $1$ at $\alpha = 0$.
Substituting in \eqref{eq:recursion} gives the step of Definition~\ref{def:calc}, with $t_\nu = t'$ at $\alpha = 0$.
\end{proof}

Changing $\delta$ by one moves $t'$ by $2$, so $\delta$ is unique off the launches at which some $t' = \pm1$ (an
$A$-graze) or some $p = 0$ (an $O$-graze): finitely many up to each hit, countably many in all. The condition $\delta \le 0$ says the step is at most $m$ in size, which is
what Lemma~\ref{lem:chord} needs; this is the meaning of \emph{in range} below. A step can exceed $m$, but only by one, which
is the limit form of the upper bound in Lemma~\ref{lem:offsets}:

\begin{lemma}[Steps in the limit]\label{lem:deltabound}
In the limit calculus every step has $\delta < G + 1 - |p|$, where $p$ is the moment before the step. In particular $\delta \le 1$.
\end{lemma}

\begin{proof}
Write $x := k_1e + k_2$ for the current state and $t$ for the offset $t'$ of the step that led to it, with $t := s$ at the launch,
where $x = 0$ and $p = s$. Then $x = p - t$: at the launch trivially, and after a step because $p' = -p + 2(k_1'e + k_2')$ and
$t' = (p' - p)/2$. Since $k_1'e + k_2' = -x + g(e - 2\delta)$, we get $t' = -2p + t + g(e - 2\delta)$, so $e - 2\delta = g(t' - t) +
2|p| > 2|p| - 2$, as $|t|, |t'| < 1$. With $e = 2G$ this is $\delta < G + 1 - |p|$, and $G < 1$.
\end{proof}

\begin{proposition}[{\cite[Lemma~2.5]{TGI}}]\label{prop:K}
Let $e = 2G \in (0, 2)$ and let $s \in (0, 1)$ be off the cut sets \textup{(}the launches at which some constraint is
tight, finitely many up to each hit\textup{)}. Along the limit calculus from $(0, 0, s)$ and the
$T_G$-orbit of $(0, s/2)$, for every $\nu$ up to closure,
\begin{gather*} \mu_\nu = (-1)^{\nu+1}k_{1,\nu}, \qquad y_\nu = (-1)^\nu p_\nu/2, \\ k_{2,\nu+1} = (-1)^\nu\, 2n_\nu,
\qquad y_{\nu+1} + y_\nu = (-1)^{\nu+1} t'_{\nu+1}. \end{gather*}
The cut sets agree, and the limit trajectory closes at hit $\ell$ if and only if the $T_G$-orbit first reaches the fold at
step $\ell - 1$. Hence the cells of the limit calculus at $e$ are the cells of $T_G$ at $G = e/2$, with the same itineraries
read through these identities, and the two have the same finite points; the step offsets are $\delta_{\nu+1} = -\sgn y_\nu\,(n_\nu
- n_{\nu-1})$.
\end{proposition}
The proof in \cite{TGI} is an induction on $\nu$ from $(0, s/2)$: the sign of $y_\nu$ is that of the next step, so $\mu_{\nu+1} =
\mu_\nu + \sgn y_\nu$; with $e = 2G$ the new position is $y_\nu - 2\mu_{\nu+1}G$ plus an even integer; and both systems choose the
even integer that puts $y_{\nu+1} + y_\nu$ in $(-1, 1)$, which is unique off the cut sets. We keep both descriptions because they
do different work: the limit calculus is the $\alpha \to 0$ limit of the billiard's own recursion, so the constraints and their
expansions in $\alpha^2$ live there, while $T_G$ is the dynamical system in which \cite{TGI, TGII, TGIII} prove what the cells and
the finite points are.


\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.3}
\setlength{\tabcolsep}{3pt}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{tabular}{L{1.7cm}|L{3.1cm}|L{2.9cm}|L{3.6cm}}
 & billiard in $P$, panel $m$ & limit calculus, $\alpha \to 0$ & $T_G$ \\ \hline
parameter & $\alpha = \pi/(2m + e)$, \newline $\varepsilon = \pi - 2m\alpha$ & $e = \varepsilon/\alpha = 2G$ & $G$; scales in $\xi = 1/(2G)$; \newline at scale $-1$ also $\vartheta = 4(\frac12 - G)$ \\
state after hit $\nu$ & $\psi_\nu = k_0\pi + k_1\varepsilon + k_2\alpha$, \newline moment $p_\nu$ & $(k_{1,\nu}, k_{2,\nu}, p_\nu)$ & $(\mu_\nu, y_\nu)$: \newline $\mu_\nu = (-1)^{\nu+1}k_{1,\nu}$, \newline $y_\nu = (-1)^\nu p_\nu/2$ \\
step $\nu$ & $\Delta_\nu = g_\nu(m + \delta_\nu)$ & $(g_\nu, \delta_\nu)$ & $(\sgn y_{\nu-1}, n_{\nu-1})$: \newline $k_{2,\nu} = (-1)^{\nu-1}2n_{\nu-1}$ \\
offset at hit $\nu$ & $t_\nu$ & $t'_\nu = (p_\nu - p_{\nu-1})/2$ & $y_\nu + y_{\nu-1} = (-1)^\nu t'_\nu$ \\
$A$-graze \newline $O$-graze & $|t_\nu| = 1$ \newline $p_\nu = 0$ & $|t'_\nu| = 1$ \newline $p_\nu = 0$ & $|y_\nu + y_{\nu-1}| = 1$ \newline $y_\nu = 0$ \\
closing & perpendicular hit $\ell$ & $k_1 = k_2 = 0$ at hit $\ell$ & first visit to the fold at step $\ell - 1$ \\
interval & fan (two beams) & cell & cell
\end{tabular}
\caption{The three descriptions of a trajectory (Proposition~\ref{prop:K}). In Section~\ref{sec:striplift}, $\lambda_\nu :=
(-1)^{\nu+1}k_{1,\nu} = \mu_\nu$, as in \cite[Lemma~3.5]{TGIII}.}
\label{tab:dict}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_dictionary.pdf}
\caption{The dictionary of Proposition~\ref{prop:K} on one trajectory. (a) Theorem~A(ST) with $j = 2$ at $m = 4$, in the polygon $P$
(Figure~\ref{fig:P}): the trajectory from the launch $s = 0.3$ in the bottom fan, hits numbered; its steps are $m, m - 1, m - 2, m - 2, m - 1, m$, and hit $6$ is
perpendicular. (b) The $T_G$-orbit of $(0, s/2)$ at the limit point $G = \frac38$ (filled) up to its first visit to the fold
(shaded), at step $5 = \ell - 1$, beside the billiard's $(\mu_\nu, (-1)^\nu p_\nu/2)$ at $m = 4$ (open); the two agree as
$\alpha \to 0$, and the itineraries agree already at $m = 4$.}
\label{fig:dictionary}
\end{figure}

In particular the step of Definition~\ref{def:calc}, which reflects $p$ in the point of $k_1'e + 2\Z$ nearest to it, is the
step of $T_G$ written in these unfolded coordinates. Lemma~\ref{lem:reversal} holds in the limit calculus, with $2r\sin\psi_\nu$ replaced by $2x_\nu$, $x_\nu :=
k_{1,\nu}e + k_{2,\nu}$, and $\cos\psi_\nu$ by $1$ \cite[Cor.~3.5]{TGI}; we use it in that form.

A hit with $x_\nu = 0$ is perpendicular in the limit, and a perpendicular hit sends a trajectory back along itself. At irrational
$e$, $x_\nu = 0$ only if $k_{1,\nu} = k_{2,\nu} = 0$; at rational $e$ the next lemma says that such a hit cannot occur before
the closing hit of a trajectory that closes.

\begin{lemma}[No early perpendicular hit]\label{lem:noperp}
Let $e \in (0, 2)$ and let $s \in (0, 1)$ be off the cut sets. If the limit trajectory from $(0, 0, s)$ closes at hit $\ell$, then
$x_\nu \ne 0$ for $1 \le \nu < \ell$.
\end{lemma}

\begin{proof}
Write $k_\nu := (k_{1,\nu}, k_{2,\nu})$, $g_\nu$, $\delta_\nu$ for the step leading to hit $\nu$, $t_\nu$ for its offset $t'$, and
$v_\nu := (g_\nu, -2g_\nu\delta_\nu)$, so that $k_\nu = -k_{\nu-1} + v_\nu$. The step depends on $k$ only through $x$: $g = \sgn p$,
$x' = -x + g(e - 2\delta)$, $\delta$ is the integer with $t' = x' - p \in (-1, 1)$, and $p' = -p + 2x'$. Put $x_0 := 0$, $t_0 :=
s$, $p_{-1} := -s$; then $p_i = -p_{i-1} + 2x_i$ and $t_i = p_i - x_i$ hold for $i \ge 0$.

Suppose $x_\nu = 0$ for some $\nu < \ell$, and take the least $\nu \ge 1$; then $k_\nu \ne 0$, as the trajectory closes first at
$\ell$. We show, for $0 \le j \le \nu$, that $x_{\nu+j} = -x_{\nu-j}$ and $p_{\nu+j} = -p_{\nu-j-1}$, and, if $j \ge 1$, that
$(g_{\nu+j}, \delta_{\nu+j}) = (-g_{\nu+1-j}, \delta_{\nu+1-j})$: the orbit retraces its first $\nu$ hits.
For $j = 0$, $x_\nu = 0$ and $p_\nu = -p_{\nu-1} + 2x_\nu$. Let $j < \nu$. Then $g_{\nu+j+1} = \sgn p_{\nu+j} = -\sgn p_{\nu-j-1} =
-g_{\nu-j}$, and the choice $\delta = \delta_{\nu-j}$ gives $x' = x_{\nu-j} - g_{\nu-j}(e - 2\delta_{\nu-j}) = -x_{\nu-j-1}$ and
$t' = x' - p_{\nu+j} = p_{\nu-j-1} - x_{\nu-j-1} = t_{\nu-j-1} \in (-1, 1)$; as $\delta$ is unique, this is the step, and
$p_{\nu+j+1} = -p_{\nu+j} + 2x' = p_{\nu-j-1} - 2x_{\nu-j-1} = -p_{\nu-j-2}$.

At $j = \nu$ the state $(x_{2\nu}, p_{2\nu}) = (0, s)$ is that of the launch, so the steps are periodic with period $2\nu$. By the
choice of $\nu$ and $x_{\nu+j} = -x_{\nu-j}$, $x$ vanishes exactly at the multiples of $\nu$. Since $v_{\nu+j} = -v_{\nu+1-j}$,
\[ k_{2\nu} = \sum_{i=1}^{2\nu} (-1)^i v_i = 2\sum_{i=1}^{\nu} (-1)^i v_i = 2(-1)^\nu k_\nu, \]
so by periodicity $k_{2n\nu} = 2n(-1)^\nu k_\nu$ and $k_{(2n+1)\nu} = (-1)^\nu k_{2n\nu} + k_\nu = (2n+1)k_\nu$, all nonzero.
A closing hit has $k = 0$, so $x = 0$, so it is a multiple of $\nu$; hence the trajectory never closes, a contradiction.
\end{proof}

In this dictionary a fan is a cell: the moment $p$ of the trajectory in $P$ is the position $\pm 2y$, and the winding $k_1$ of
the incidence angle is the level $\mu$. A cell is \emph{in range} if every step has $\delta \le 0$, i.e.\ every step is at most $m$
in size; a finite point is in range if all its cells are. By Lemma~\ref{lem:reduction} and Lemma~\ref{lem:chord} these are the cells that can be realised by
step sequences of $P$ in large panels, with every step of size at most $m$; by Lemma~\ref{lem:deltabound} and Lemma~\ref{rem:overstep}
every cell's steps have size at most $m + 1$. No statement of this paper depends on being in range, since
Theorem~\ref{thm:L} allows steps of size $m + 1$; the term is that of \cite{TGIII}, and we keep it to mark the points that lie
outside the in-range results there.
Table~\ref{tab:dict} collects the three descriptions of a trajectory and the coordinates of the parameter, and Figure~\ref{fig:dictionary} shows them on one trajectory.

The limits of the three families of Theorem~A are treated with their lifts: (F) in Corollary~\ref{cor:cornerslift}, (ST) in
Corollary~\ref{cor:STlift}, and the four-beam family after Corollary~\ref{cor:conv}.

\section{The lift}\label{sec:lift}

Fix a sequence $\Sigma = (D^1, \dots, D^N)$ of step sequences (\emph{shapes}), each ending in a perpendicular hit, all of whose
steps are $\pm(m + \delta)$ with fixed integers $\delta \le 1$ (Lemma~\ref{lem:deltabound}). In panel $m$ each $D^i$ is realised on an interval of launches
cut out by finitely many affine constraints, $0 < s < 1$, $|t_\nu| < 1$, $\sgn p_{\nu-1} = g_\nu$ and $\cos\psi_\nu > 0$, whose
coefficients are analytic in $(e, \alpha^2)$ (Lemma~\ref{lem:reduction}); at $\alpha = 0$ they are the constraints of the
limit calculus. We say a constraint is \emph{tight} at a point if it holds with equality there. For two constraints of a
shape, the difference of the launch heights at which they are tight is then analytic in $(e, \alpha^2)$; write it $\gamma(e,
\alpha^2) = \gamma_0(e) + \gamma_2(e)\alpha^2 + O(\alpha^4)$, and write $\gamma(e) := \gamma_0(e)$ for its limit. If $\gamma(e^*) =
0$ and $\gamma'(e^*) \ne 0$, its zero set near $(e^*, 0)$ is an analytic curve $e = e(\alpha^2)$, the \emph{gluing curve}, with
$e(\alpha^2) = e^* + e_2\alpha^2 + O(\alpha^4)$, $e_2 := -\gamma_2(e^*)/\gamma'(e^*)$.

\begin{definition}\label{def:nondeg}
A finite point $G^* = e^*/2$ of $T_G$, with cells realised by the shapes $D^1, \dots, D^N$ (bottom to top) in the limit
calculus at $e^*$, is \emph{non-degenerate} if:
\begin{enumerate}
\item[(H1)] the cells tile $(0, 1)$ in order;
\item[(H2)] one cell, the \emph{gluing} cell, has a \emph{designated pair} of distinct tight constraints at each end: an
$A$-graze ($t = \pm 1$) and an $O$-graze ($p = 0$) at one end, and their images under the reversal of
Lemma~\ref{lem:reversal} at the other (the image of an $A$-graze at the closing hit is the end $s = 1$ of the leg); any further
constraint tight at an end of the gluing cell is subject to (H5); every end in $(0, 1)$ of a cell other than the gluing cell
has exactly one tight constraint;
\item[(H3)] at every junction in $(0, 1)$, including the ends of the gluing cell, the two adjacent shapes share their first
$\nu - 1$ steps and either take adjacent steps at hit $\nu$ (same sign, $\delta$ differing by one, so that the common end is a
vertex, $t_\nu = \mp1$), or both have $p_{\nu-1} = 0$ there; at an end of the gluing cell this constraint of hit $\nu$ is a
member of the designated pair;
\item[(H4)] the difference $\gamma$ of the launch heights at which the two designated constraints of (H2) are tight has
$\gamma'(e^*) \ne 0$, so that it has a gluing curve;
\item[(H5)] every other constraint is strict on the closed cell at $e^*$, or tight at one end with a positive coefficient of
$\alpha^2$ along the gluing curve of (H4).
\end{enumerate}
\end{definition}

\begin{remark}\label{rem:kink}
In the language of the atlas \cite[Prop.~0]{TGI}, where every cut is a line $s = Ae + C$ with $A, C \in \Z$ and the
\emph{kink} of a cell is the spread of the slopes of the lines tight at an end, (H2) and (H4) say that one cell, the gluing
cell, is kinked, each of its ends lying on the two lines of its designated pair, whose slopes differ by $\gamma'(e^*) \ne 0$
(further lines through an end are allowed, subject to (H5)), and that every other cell has a single line through each of its
ends in $(0, 1)$, so is not kinked. (H5) is the one condition that only the billiard sees. Away from the gluing cell, (H3)
follows from (H1) and (H2), by the argument of \cite[Lemma~3.5, Step~6]{TGIII}: at a junction $s_0$ of two cells, let $\nu$
be the first hit at which the orbit of $s_0$ meets a cut; the two cells agree up to hit $\nu - 1$, and that cut is tight at
$s_0$ for each of them, hence by (H2) the only constraint tight there, so they take adjacent steps at hit $\nu$ or both have
$p_{\nu-1} = 0$. At an end of the gluing cell (H3) says more: the junction constraint is a member of the designated pair.
Figure~\ref{fig:kink}(a) shows a kinked gluing cell; panel (b) shows what goes wrong at a degenerate point.
\end{remark}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_kink.pdf}
\caption{(a) Non-degeneracy at the class point $G^* = \frac9{92}$ ($K = 0$, $\xi^* = [5; 9]$): the cells of the limit calculus in
the $(s, e)$ plane near $e^* = \frac9{46}$, coloured by itinerary (white: not closed within $300$ hits). At $e^*$ six cells tile
$(0, 1)$; the first, $(0, \frac9{23})$, is cut off on the left. The gluing cell starts at $s_K = \frac9{23}$, where its designated
pair, the $O$-graze line $s = 2e$ and the $A$-graze line $s = 48e - 9$, cross transversally; their slopes $ds/de$ differ by
$\gamma'(e^*) = q/2 = 46$. Every other junction is a single line. (b) The degenerate point $G^* = \frac5{28}$: in panel $m = 12$,
the launch intervals realised by the three fans of its own shape as $G$ varies. The $14$- and $2$-hit fans meet only for $G \gtrsim
0.173$, while the $18$- and $14$-hit fans leave a gap across the window: no $G$ closes both junctions, and the least gap over the
panel is about $0.023$ (Remark~\ref{rem:gap528}).}
\label{fig:kink}
\end{figure}

\begin{remark}\label{rem:onegluing}
By (H2) and (H3) the lift of Theorem~\ref{thm:L} has exactly one fan at an end of which an $A$-graze and an $O$-graze are both
tight: the lift of the gluing cell. Every finite partition at an irrational angle has exactly one such fan
\cite[Prop.~3.6]{FPA}, so the single gluing cell of (H2) is the form that every finite partition at an irrational angle takes.
\end{remark}

The step word $(g_\nu, \delta_\nu)$ of every cell is a palindrome \cite[Prop.~0]{TGI}. A palindromic step word of even length $n$ has palindromic incidences at
every $m$: by \eqref{eq:recursion}, $\psi_n \equiv \sum_{i=1}^n (-1)^{n-i}(\pi - 2\Delta_i\alpha)$, whose terms cancel in
pairs $i \leftrightarrow n + 1 - i$, so $\psi_n = 0$, and running the recursion backwards from $\psi_n = 0$ gives $\psi_{n -
\nu} = \psi_\nu$. So Lemma~\ref{lem:reversal} applies to every shape.

\begin{theorem}\label{thm:L}
Let $G^* = e^*/2$ be a non-degenerate finite point of $T_G$, with shapes $\Sigma$. Then there is $M(\Sigma)$ such that for every
$m \ge M(\Sigma)$ there is an angle $\alpha(m)$ in panel $m$ at which $n(\alpha) < \infty$ and the fans are exactly $\Sigma$.
Along these angles $e = e^* + e_2\alpha^2 + O(\alpha^4)$, i.e.\ $G = G^* + \kappa/m^2 + O(m^{-3})$ with $\kappa = \pi^2 e_2/8$.
\end{theorem}

\begin{proof}
By (H4) the equation of the gluing pair has its gluing curve $e(\alpha^2)$
through $e^*$, and $\alpha = \pi/(2m + e(\alpha^2))$ has a unique small solution for $m$ large. At a junction of type (H3)
the two shapes coincide up to hit $\nu - 1$, so their common end is the same point for every $\alpha$. The gluing pair is tight
at the same point of the inner end by construction, and at the far end by Lemma~\ref{lem:reversal}, since the reversal maps
the inner pair onto the far pair. At each end of the gluing cell that lies in $(0, 1)$ the neighbouring shape ends at the zero
of a member of the pair, by (H3), so it ends at the same point. Every remaining constraint is affine in $s$, so its minimum over a cell is attained at an
end, where its value is analytic in $\alpha^2$: positive at $\alpha = 0$, or of the form $c\alpha^2 + O(\alpha^4)$ with $c >
0$ by (H5). So for $\alpha$ small all constraints are strict on every open cell. The steps satisfy $1 \le |\Delta| \le m + 1$ once
$m \ge \max(2, 1 - \min\delta)$, and $\cos\psi = 1 - O(\alpha^2) > 0$, so Lemma~\ref{lem:chord}, with
Lemma~\ref{rem:overstep} for a step of size $m + 1$, realises each shape on its interval,
and the intervals tile $(0, 1)$: the partition is finite, with the fans $\Sigma$, provided no hit before the last is
perpendicular. As $k_0$ is even, $\psi_\nu \equiv x_\nu\alpha \pmod{2\pi}$ with $x_\nu := k_{1,\nu}e + k_{2,\nu}$, and $x_\nu$ is
bounded along a shape, so for $m$ large the hit $\nu$ is perpendicular only if $x_\nu(e(\alpha^2)) = 0$. Before the last hit
$x_\nu(e^*) \ne 0$, by Lemma~\ref{lem:noperp} applied at $e^*$ to a launch inside the cell; so $x_\nu(e(\alpha^2)) \ne 0$ for
$\alpha$ small, whether or not the gluing curve is constant.
Finally $G = e/2$ and $\alpha = \pi/(2(m +
G))$ give $G - G^* = e_2\alpha^2/2 + O(\alpha^4) = \pi^2 e_2/(8m^2) + O(m^{-3})$.
\end{proof}


The lift is a persistence statement inside the family of right triangles only: in the space of all triangles every periodic
billiard path in a right triangle is unstable \cite[Thm.~1]{Hoo07}.

The proof of Theorem~\ref{thm:L} can be made quantitative, which gives an explicit $M(\Sigma)$.

\begin{proposition}[Effective lift]\label{prop:Leff}
Let $G^* = e^*/2$ and $\Sigma$ be as in Theorem~\ref{thm:L}, fix a rational $\mathsf r$ with $0 < \mathsf r \le \min(e^*, 2 -
e^*)/2$, and put $\alpha_+(m) := \frac{22}{7}/(2m + e^* - \mathsf r)$. If $m \ge \max(2, 1 - \min\delta)$ and the inequalities
\textup{(a)--(d)} of Appendix~\ref{app:Leff} hold at $\alpha_+(m)$ \textup{(}\textup{(a)} bounds $\alpha_+$ so that the remainder
bounds apply, \textup{(b)} places a root of the gluing equation within distance less than $\mathsf r$ of $e^*$, \textup{(c)} keeps
every other constraint positive at every cell end, using its expansion to order $\alpha^2$ and an explicit bound on the
remainder, \textup{(d)} keeps the hits before the last non-perpendicular\textup{)}, then they hold at every $m' \ge m$, and in every panel $m' \ge m$ there is an
angle $\alpha = \pi/(2m' + e)$ with $n(\alpha) < \infty$ and fans exactly $\Sigma$, where $|e - e^* - e_2\alpha^2| \le
\mathsf E\alpha^4$ \textup{(}$\mathsf E$ is defined in Appendix~\ref{app:Leff}, \emph{The gluing root}\textup{)}. The inequalities
\textup{(a)--(d)} hold for all large $m$: $\alpha_+(m) \to 0$, by \textup{(H5)} each value in \textup{(c)} has $v^{(0)} > 0$, or
$v^{(0)} = 0$ and $v^{(2)} > 0$, and by Lemma~\ref{lem:noperp} each $x_\nu(e^*)$ in \textup{(d)} is nonzero.
They compare rational numbers computed from $\Sigma$, $e^*$ and $\mathsf r$; so
Theorem~\ref{thm:L} holds with $M(\Sigma) := M_{\mathrm{eff}}(\Sigma)$, the least such $m$, a finite computation in rational
arithmetic.
\end{proposition}

Every constraint and the gluing difference $\gamma$ are combinations of $1$, $2\cot\alpha\,\sin(x\alpha)$ and $\cos(x\alpha)$; their
Taylor remainders to order $\alpha^4$ are bounded explicitly, and the implicit-function step becomes an intermediate-value
argument on an explicit interval. The proof is in Appendix~\ref{app:Leff}.

\begin{remark}\label{rem:Leff}
The deposited code (Appendix~\ref{app:computer}) evaluates $M_{\mathrm{eff}}$ at $59$ non-degenerate points (ten of the
twelve of Appendix~\ref{app:computer}, $25$ points of $(\frac16, \frac14)$ and $24$ points of the class \eqref{eq:rule}) and
compares it with the least $m$ from which a numerical check, not part of any proof, finds the partition finite with fans
$\Sigma$. $M_{\mathrm{eff}}$ is larger by a factor between $1.65$ and $7.53$; at $G^* = \frac38$ it is $5$, where Theorem~A(ST)
gives $3$. The numerical threshold was predicted, to within one panel, by the second-order terms $v^{(0)} + v^{(2)}\alpha^2$
(Appendix~\ref{app:Leff}) alone, and on the class it was $1 - \min\delta$ at every point tested.
\end{remark}

Irrationality comes from comparing two sizes: a rational angle near a lift has a
large denominator, while $\sigma$ at a lift has degree $O(m)$.

\begin{proposition}\label{prop:Lirr}
In Theorem~\ref{thm:L}, either $\alpha(m)/\pi$ is irrational for every sufficiently large $m$, or $\alpha(m) = \pi/(2m +
e^*)$ for every sufficiently large $m$. If $e_2 \ne 0$, the first case holds, and $\alpha(m)/\pi \notin \Q$ for every $m \ge
M_{\mathrm{irr}}(\Sigma)$, the least $m \ge M_{\mathrm{eff}}(\Sigma)$ with
\begin{equation}\label{eq:Mirr}
\alpha_+^2 < \frac{|e_2|}{\mathsf E} \qquad\text{and}\qquad 2m \ge 8q\,\bigl(|e_2|\alpha_+^2 + \mathsf E\alpha_+^4\bigr)\bigl((2m +
3)\ell_{\max} + 1\bigr)^2,
\end{equation}
where $\alpha_+ = \alpha_+(m)$ and $\mathsf E$ are as in Proposition~\ref{prop:Leff} at $m = M_{\mathrm{eff}}(\Sigma)$, $q$ is
the denominator of $G^*$ and $\ell_{\max}$ the largest number of hits of a shape of $\Sigma$; this too is a finite computation in rational
arithmetic.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:reduction} the constraints depend on $(e, \alpha)$ only, so the solution curve $e(\alpha^2)$ in the proof of
Theorem~\ref{thm:L} does not depend on $m$, and $\alpha(m)$ is the small solution of $\alpha = \pi/(2m + e(\alpha^2))$. If
$e(\alpha^2) \equiv e^*$ we are in the second case; conversely, in the second case $e(\alpha(m)^2) = e^*$ along $\alpha(m) \to 0$, so the
analytic curve is constant. Otherwise $e(\alpha^2) - e^* = c\alpha^{2k}(1 + O(\alpha^2))$ with $c \ne
0$, $k \ge 1$ ($k = 1$ if $e_2 \ne 0$), so $G_m := e(\alpha(m)^2)/2$ satisfies $0 < |G_m - G^*| \le C/m^2$ for large $m$.
The point $G^*$ is rational: at $\alpha = 0$ every constraint is affine in $(s, e)$ with integer coefficients
(Definition~\ref{def:calc}), so $\gamma$ is affine in $e$ with rational coefficients, and $\gamma'(e^*) \ne 0$ by (H4); write $G^* =
a/q$. Suppose $\alpha(m) = \pi u/v$ in lowest terms. Then $2(m + G_m) = v/u$, so $2uG_m \in \Z$ and $1/(2qu) \le |G_m - G^*|
\le C/m^2$; hence $u \ge m^2/(2qC)$ and $v > 2mu \ge m^3/(qC)$, and $\sigma = 2 + 2\cos(2\pi u/v)$ has degree $\varphi(v)/2$ over $\Q$ \cite{Leh33}, which is
at least $\sqrt{v/8}$. On the other hand, at $\alpha(m)$ the designated pair is an $A$-graze and an $O$-graze at the same
launch height $s$. Unfolded by $\Gamma$, the trajectory leaving $L_1 = [0, i]$ perpendicularly at height $s$ is the horizontal
line $\operatorname{Im} z = s$, so an image $w(A)$ and an image $w'(O)$ have the same height $s$, and by Lemma~\ref{lem:parity}
$\sigma$ is a root of $\Phi := f_w - Xg_{w'} \in \Z[X]$, which is nonzero as $\Phi(0) = \pm1$. By Lemma~\ref{lem:degree}, $\deg
f_w$, $\deg g_{w'} \le R$, where $R$ is the number of reflections along this trajectory up to the two grazes; a chord sweeps less than $\pi$ about $O$, as any segment not through $O$ does, so it crosses fewer than $\pi/\alpha + 1 < 2m
+ 3$ of the rays from $O$ at the multiples of $\alpha$, each crossing a reflection in a copy of a side, and each hit adds one
reflection in a copy of $L_1$; so $R \le (2m + 3)\ell_{\max}$ for a shape with $\ell_{\max}$
hits. So $\deg \Phi \le R + 1 = O(m)$, which is less than $\sqrt{v/8} \ge (m^3/(8qC))^{1/2}$ once $m$ is large.

\emph{The threshold.} Let $e_2 \ne 0$ and $m \ge M_{\mathrm{eff}}(\Sigma)$. By Proposition~\ref{prop:Leff}, $\alpha(m) <
\alpha_+(m)$ and $|e - e^* - e_2\alpha^2| \le \mathsf E\alpha^4$ with the constant $\mathsf E$ of $M_{\mathrm{eff}}$, since
$\mathsf E$ increases with $\alpha_+$ (Appendix~\ref{app:Leff}). The first inequality of \eqref{eq:Mirr} gives $|e - e^*| \ge
|e_2|\alpha^2 - \mathsf E\alpha^4 > 0$. If $\alpha(m) = \pi u/v$ in lowest terms, then, as above, $1/(qu) \le |e - e^*| \le
|e_2|\alpha^2 + \mathsf E\alpha^4$ and $v > 2mu$, so $v > 2m/(q(|e_2|\alpha_+^2 + \mathsf E\alpha_+^4)) \ge 8((2m + 3)\ell_{\max} + 1)^2$
by the second inequality, and $\deg \sigma \ge \sqrt{v/8} > (2m + 3)\ell_{\max} + 1 \ge \deg \Phi$, a contradiction. Both inequalities persist
as $m$ grows: $\alpha_+$ decreases, the left side $2m$ increases, and the right side does not, as $((2m + 3)\ell_{\max} + 1)\alpha_+$
decreases when $H(e^* - \mathsf r) < 3H + 1$, which holds as $G^* < \frac12$.
\end{proof}

\begin{remark}\label{rem:unit}
The proof shows more about the lifted angles: $\sigma = 4\cos^2\alpha(m)$ is a root of $\Phi \in \Z[X]$ with $\Phi(0) = \pm1$ and
$\deg\Phi \le (2m + 3)\ell_{\max} + 1$, so $\sigma$ is algebraic of degree $O(m)$, and $\Phi(\sigma) = 0$ exhibits the unit $1/\sigma \in
\Z[\sigma]$ that \cite[Thm.~1.1]{BN} requires of every finite partition at an irrational angle. Whether $\sigma$ is moreover an
algebraic integer depends on the leading coefficient of $\Phi$, which the proof does not control. With Theorem~\ref{thm:striplift}
this gives, at every scale, infinitely many irrational angles of this kind, each computable: in every panel from the threshold
$M_{\mathrm{eff}}(\Sigma)$ of Proposition~\ref{prop:Leff}, which depends on the point, it is the root of the gluing equation
$\gamma = 0$, a finite trigonometric sum.
\end{remark}

At the twelve finite points of $T_G$ with denominator at most $24$, $e_2$ is nonzero (nine are covered by
Corollaries~\ref{cor:cornerslift} and~\ref{cor:STlift} and Theorem~\ref{thm:striplift}; at $\frac5{24}$, $\frac3{16}$, $\frac1{16}$
it is an exact computation, Appendix~\ref{app:computer}).

\begin{example}\label{ex:38}
At $G^* = \frac38$ ($e^* = \frac34$) the limit calculus has two cells, with shapes (numbered as in Theorem~A(ST), from the top)
$D_1 = (m, m)$ on top and $D_2 = (m, m-1, m-2, m-2, m-1, m)$ below: the case $j = 2$ of Theorem~A(ST). The gluing cell is $D_2$; its bottom end at $s = 0$ is where an
$A$-graze and an $O$-graze meet, and (H1)--(H5) hold with all inequalities strict. The second-order term is $e_2 =
45/128$, so $\kappa = 0.434\ldots$ (compare Section~\ref{sec:near}).
\end{example}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig3.pdf}
\caption{Example~\ref{ex:38}. (a) The two fans of Theorem~A(ST) with $j = 2$ at $m = 4$: three trajectories each from
$D_1 = (m, m)$ (top) and $D_2 = (m, m-1, m-2, m-2, m-1, m)$ (bottom). (b) The cells of the limit calculus in the $(s, e)$
plane near $e^* = \frac34$ ($G^* = \frac38$), shaded by closing hit; white launches have not closed after $400$ hits. The
cell $(2e - 1, 1)$ closes at hit $2$ for every $e$. The cell closing at hit $6$ fills $(0, 2e - 1)$ only on the line $e =
e^*$: above, it still reaches that cell, but its lower end leaves $s = 0$ with $ds/de = q/2 = 4$ (visual slope $\frac14$, as $e$ is
vertical), where $q = 8$ (the transversal crossing of the
$O$-graze $s = 0$ with the $A$-graze at hit $4$ that (H4) asks for); below, it starts at $0$ but its upper end falls short of that
cell.}
\label{fig:38}
\end{figure}

\begin{corollary}[The corners: limit cells and lift]\label{cor:cornerslift}
Let $J \ge 1$. The corner $G^*_J := 1/(2J(J+1))$ is a finite point of $T_G$ whose leg has exactly $J$ cells, $(b^*_{i-1},
b^*_i)$ with $b^*_i := i(i+1)/(J(J+1))$, $i = 1, \dots, J$, each with every step of size exactly $m$ in the lift ($\delta
\equiv 0$). It is non-degenerate, with $e_2 = (2J+1)^2/(12J^2(J+1)^2) > 0$. So Theorem~\ref{thm:L} applies to it; in panel $m$
the angle it gives is the root of \eqref{eq:F}, and $G = G^*_J + \pi^2(2J+1)^2/(96J^2(J+1)^2m^2) + O(m^{-3})$.
\end{corollary}

\begin{proof}
Put $e := 2G^*_J = 1/(J(J+1))$, so $b^*_i = e\,i(i+1)$. The cells are a statement about $T_G$ alone: by
\cite[Prop.~3.3]{TGIII} the leg of $T_G$ at $G^*_J$ has exactly the $J$ cells $(b^*_{i-1}, b^*_i)$, along each of which the
orbit falls freely, with every step $\delta = 0$, so all steps of the shapes are $\pm m$.
In the limit calculus (the proof of Theorem~A(F) \cite[\S4.1]{FPA} with $2r\sin(h\varepsilon)$
replaced by $2he$ and $\cos\psi_\nu$ by $1$) the moments $\bar p_\nu := (-1)^\nu p_\nu$ of cell $i$ are $\bar p_\nu = s - b^*_\nu$ for $\nu
\le i$ and $\bar p_{i+l} = s - b^*_i - b^*_{i-1} + b^*_{i-l-1}$ for $0 \le l \le i-1$, the offsets are $|t_\nu| = |\bar p_\nu +
\bar p_{\nu-1}|/2$, and $t_{2i} = -p_{2i-1}$. On the closed cell the sign constraints $\bar p_\nu > 0$ ($\nu < i$) and $\bar p_i < 0$ are
tight only for $\nu = i - 1$ at $b^*_{i-1}$, resp.\ at $b^*_i$, and $\bar p_{i+l} \le -(b^*_{i-1} - b^*_{i-l-1}) < 0$ for $1 \le l
\le i-1$. For the offsets, $0 < 2s - b^*_\nu - b^*_{\nu-1} \le 2 - 2e$ for $\nu < i$; $|t_i| \le ei \le 1/(J+1)$;
$|t_{i+l}| \le (2 - b^*_h - b^*_{h-1})/2 < 1$ with $h = i - l \ge 1$; and $|t_{2i}| = b^*_i + b^*_{i-1} - s$, which is $1$
only for $i = J$ at $s = b^*_{J-1}$. So the gluing cell is cell $J$, with the designated pair $p_{J-1} = 0$, $t_{2J} = -1$
at $b^*_{J-1}$ and its reversal image $p_J = 0$, $s = 1$ at the top; every other end in $(0, 1)$ has the single tight
constraint $p_{i-1} = 0$, resp.\ $p_i = 0$; adjacent cells share hits $1, \dots, i$ and both have $p_i = 0$ at $b^*_i$; and
nothing else is tight but the leg end $s > 0$ (that is, $p_0 > 0$) at $s = 0$. This is (H1)--(H3) and (H5), and $\gamma(e) =
eJ(J+1) - 1$ gives (H4).

At finite $\alpha$ the gluing pair is $s = 1$ against $p_J = 0$, which holds at $s = b_J = 2\cot\alpha\sum_{l \le J}
\sin(le\alpha)$ \cite[\S4.1]{FPA}. Since $\cot\alpha\,\sin(le\alpha) = le - \alpha^2(le/3 + l^3e^3/6) + O(\alpha^4)$,
\[ b_J = eJ(J+1)\Bigl[1 - \frac{\alpha^2}3 - \frac{e^2J(J+1)\alpha^2}{12}\Bigr] + O(\alpha^4), \]
and $b_J = 1$ along $e = e^* + e_2\alpha^2$, $e^*J(J+1) = 1$, gives $e_2 = e^*/3 + e^{*2}/12 = (2J+1)^2/(12J^2(J+1)^2)$. The
angle of Theorem~\ref{thm:L} has the fans of Theorem~A(F), and it lies in the window of Theorem~A(F), as $\varepsilon = 2\alpha G
= \pi G/(m + G)$ with $G \to G^*_J = 1/(2J(J+1))$; so it solves $b_J = 1$ there, where the root is unique.
\end{proof}

The limit points are $\frac14, \frac1{12}, \frac1{24}, \dots$; only $J = 1$ reaches the closed range $[\frac14, \frac12)$.

\section{Every point of the class lifts}\label{sec:striplift}
Write $\xi := 1/(2G)$. For an integer $K \ge -1$ the \emph{scale} $K$ is $(K+1)(K+2) < \xi < (K+2)(K+3)$, and its \emph{bottom
strip} is $c_K < \xi < c_K + 1$, $c_K := (K+2)(K+3) - 1$. The class of Theorem~1(2) is the set of points of the bottom strips
with
\begin{equation}\label{eq:rule}
\xi = [c_K; a_1, \dots, a_n], \qquad n \text{ odd},\quad a_1 \text{ odd},\quad a_2, \dots, a_n \text{ even},
\end{equation}
in the expansion whose last digit is at least $2$; by \cite[Thm.~1]{TGIII} these are exactly the finite points of the bottom
strip of scale $K$ all of whose cells stay at scale $K$. The one-digit row $\xi = [1; 2j - 1]$ at $K = -1$ is
$G = \frac12 - 1/(4j)$, the limit of Theorem~A(ST). Figure~\ref{fig:paramline} shows the scales, their bottom strips and the class.

Fix $K \ge -1$ and a point $G^* = r/q$ of the class \eqref{eq:rule} (in this section $r$ is this numerator, not $\cot\alpha$;
the notation is that of \cite[Lemma~3.5]{TGIII}), so $\xi^* = 1/(2G^*) = [c; a_1, \dots, a_n]$ with
$c := c_K$. Put $e^* := 2G^*$ and $s_K := (K+1)(K+2)e^*$. By \cite[Thm.~1]{TGI}, $4 \mid q$,
so the numerator $r$ is odd; put $b := q/2 - rc$, so that $\xi^* - c = b/r$ in lowest terms. At $K = -1$, $c = 1$ and $s_K = 0$, and the
class is $G^* = \frac12 - \vartheta^*/4$ with $\vartheta^* = [0; c_1, \dots, c_{2n}]$, $c_{2i} \equiv 0 \pmod 4$ for $1 \le i < n$ and
$c_{2n} \equiv 1 \pmod 4$ \cite[Thm.~2 and Rem.~3.2]{TGIII}. Along an orbit of the limit calculus write $\lambda_\nu := (-1)^{\nu+1}k_{1,\nu}$,
which is the level $\mu_\nu$ (Proposition~\ref{prop:K}), as in \cite[Lemma~3.5]{TGIII}.

\emph{The shape of the gluing cell.} A launch just above $s_K$ climbs one level per hit to level $K + 2$ and comes back down to
level $1$ (hits $1, \dots, 2K + 3$); it then alternates between levels $1$ and $0$, the \emph{core}, where its orbit follows the
Aaronson--Keane walk of room $0$, the rotation by $\xi^* - c = b/r$ (\cite[Thm.~1]{TGII}; for orientation only); and it leaves along the mirror image of its
climb, as the reversal requires. The lower end $s_K$ of its cell is the launch whose climb meets an image of $O$ at hit $K + 1$;
on the class the same launch also meets an image of $A$ inside the core, at the hit $\nu_0 = q/2 - (K+1)(K+2)$, where $k_1 = 0$.
The zero lines of these two grazes have slopes $(K+1)(K+2)$ and $q/2 + (K+1)(K+2)$ in $e$, so they cross transversally at
$e^*$: this is the kink of Remark~\ref{rem:kink}. Every other end in $(0, 1)$ is a single graze (part~(3) below).

\begin{lemma}[{Cells at a class point, \cite[Lemma~3.5]{TGIII}}]\label{lem:classcells}
$G^*$ is a finite point of $T_G$ in range, its cells tile $(0, 1)$ in order, and:
\begin{enumerate}
\item the \emph{gluing cell} $C_g = (s_K, \mathrm{hi})$ is the lowest cell above $s_K$ \textup{(}at $K = -1$ the bottom
cell\textup{)}. Along its itinerary $\lambda_\nu = \min(\nu, 2K + 4 - \nu)$ with $\delta = 0$ and $k_2 = 0$ for $1 \le \nu \le
2K + 3$; for some $N_c \ge 2$ the hits $2K + 3, \dots, 2K + 3 + 2N_c$ form a \emph{core}, with $\lambda = 1$ at odd and $\lambda = 0$ at even hits;
the last $2K + 3$ steps are the first $2K + 3$ reversed, and $\ell = 2N_c + 4K + 6$;
\item exactly two constraints are tight at $s_K$, besides the end $s > 0$ of the leg at $K = -1$, which lies on the zero line
of $p_0 = s$: the $O$-graze $p_{K+1} = 0$ and the $A$-graze $t_{\nu_0} = \pm1$, where $\nu_0 := q/2 -
(K+1)(K+2)$ is even and is a hit of the core, with $k_{1,\nu_0} = 0$; exactly their images under the reversal of
Lemma~\ref{lem:reversal} \textup{(}in its limit form, Section~\ref{sec:calculus}\textup{)} are tight at $\mathrm{hi}$; their zero lines are $s = (K+1)(K+2)e$ and $s = (2(K+1)(K+2) + \nu_0)e +
\mathrm{const}$, so the difference $\gamma(e)$ of the two launch heights has $\gamma'(e^*) = (K+1)(K+2) + \nu_0 = q/2$;
\item every end in $(0, 1)$ of a cell other than $C_g$ has exactly one tight constraint, and at every junction the two adjacent cells share
their first $\nu - 1$ steps and either take adjacent steps at hit $\nu$ \textup{(}same sign, $\delta$ differing by
one\textup{)} or both have $p_{\nu-1} = 0$ there; at the lower end of $C_g$ \textup{(}$K \ge 0$\textup{)} the cell below shares
hits $1, \dots, K + 1$ with $C_g$ and both have $p_{K+1} = 0$, and at its upper end the first cut met is $t_{\ell - \nu_0}$.
\end{enumerate}
\end{lemma}

\begin{theorem}\label{thm:striplift}
$G^*$ is a non-degenerate finite point of $T_G$, with gluing cell $C_g$ and the designated pair of
Lemma~\ref{lem:classcells}\textup{(2)}. Its coefficient $e_2$ is nonzero, so $G^*$ lifts as in Theorem~\ref{thm:L}, with one fan
for each of its cells, at angles that are irrational multiples of $\pi$ for all large $m$.
\end{theorem}

\begin{proof}
\emph{Non-degeneracy.} (H1) holds by Lemma~\ref{lem:classcells}; (H2) and (H4) are
Lemma~\ref{lem:classcells}(2) together with the first half of (3), and (H3) is the second half of (3). For (H5): every remaining
constraint is affine in $s$, positive on the open cell, and by Lemma~\ref{lem:classcells}(2)--(3) not tight at either end, so
it is positive on the closed cell. Theorem~\ref{thm:L} applies.

\emph{$e_2 \ne 0$.} The reason is arithmetic. The quantity $Z := 6(q/2)^3\gamma_2$ below is a cubic form in integers
$\hat x_i$, and modulo $2q$ only the cubes of the levels survive; along the gluing cell the levels are fixed by
Lemma~\ref{lem:classcells}(1), the descent $K + 2, \dots, 1$ and the core's alternating $1, 0$, so $Z/2 \equiv r^3\mathcal S
\pmod q$ with $\mathcal S$ determined by the scale and $q$ alone, and $q \nmid \mathcal S$. In detail: at finite $\alpha$, $p_\nu = (-1)^\nu s + \Pi_\nu$ with $\Pi_\nu = -\Pi_{\nu-1} + w_\nu$, $w = 2\cot\alpha\,
\sin(x\alpha) = 2x - \alpha^2 f(x) + O(\alpha^4)$, $f(x) := x(x^2 + 2)/3$, and $\cos\psi = \cos(x\alpha) = 1 - \alpha^2x^2/2 +
O(\alpha^4)$, where $x_\nu := k_{1,\nu}e + k_{2,\nu}$ ($k_0$ and $k_2$ stay even, Section~\ref{sec:calculus}, so $\psi_\nu \equiv x_\nu\alpha$
modulo $2\pi$). The two
constraints of the pair are tight at $s_O = (-1)^K \Pi_{K+1}$ and at $s_A = (-1)^{\nu_0}(\omega\cos\psi_{\nu_0} - (\Pi_{\nu_0} - \Pi_{\nu_0-1})/2)$, $\omega
:= t_{\nu_0}(s_K) = \pm1$. The coefficient of $\alpha^2$ in $\gamma = s_A - s_O$ at $e^*$ is, as $\nu_0$ is even,
\[ \gamma_2 = \sum_{i = K+2}^{\nu_0-1} (-1)^i f(x_i) + \tfrac12\bigl(f(x_{\nu_0}) - \omega x_{\nu_0}^2\bigr), \]
and $e_2 = -\gamma_2/\gamma'(e^*)$. Put $\hat x_i := (q/2)x_i = k_{1,i}r + (k_{2,i}/2)q \in \Z$. Then
\[ Z := 6(q/2)^3\gamma_2 = 2\sum_{i = K+2}^{\nu_0-1} (-1)^i\bigl(\hat x_i^3 + \tfrac{q^2}2\hat x_i\bigr) + \hat x_{\nu_0}^3 + \tfrac{q^2}2\hat x_{\nu_0} -
3\omega\tfrac q2\hat x_{\nu_0}^2. \]
Modulo $2q$: $2\hat x_i^3 \equiv 2k_{1,i}^3r^3$ (as $k_{2,i}$ is even), $q^2\hat x_i \equiv 0$, and $\hat x_{\nu_0} = (k_{2,\nu_0}/2)q$ makes the terms
at $\nu_0$ vanish ($4 \mid q$). So $Z \equiv 2r^3\mathcal S \pmod{2q}$ with
\[ \mathcal S := \sum_{i = K+2}^{\nu_0-1} (-1)^i k_{1,i}^3 = -\sum_{j=1}^{K+2} j^3 - \frac{\nu_0 - 2K - 4}2 = -\frac{c^2 - 1 + q}4: \]
by Lemma~\ref{lem:classcells}(1) the descent $i = K + 2, \dots, 2K + 3$ contributes $-\lambda^3$ for each $\lambda = K + 2, \dots,
1$, and the core $-1$ at each odd $i$; the sum of cubes is $((c + 1)/2)^2$ and $(\nu_0 - 2K - 4)/2 = q/4 - (c + 1)/2$. So $Z/2 \equiv -r^3(c^2 - 1 + q)/4 \pmod q$. If that
were $0$, then, $r$ being prime to
$q$, $c^2 - 1 \equiv -q \pmod{4q}$. At $K = -1$ ($c = 1$) this reads $q \equiv 0 \pmod{4q}$, which is false. For $K \ge 0$ it gives
$q \mid c^2 - 1$, but $q \nmid c^2 - 1$: if $r \le c$, then $rc + b \mid c^2 - 1$ would give $rc
+ b \mid r^2(c^2 - 1) - (rc + b)(rc - b) = b^2 - r^2$, while $0 < r^2 - b^2 < r^2 \le rc < rc + b$; if $r > c$, then $q > 2rc > c^2 - 1
> 0$. So $\gamma_2 \ne 0$ and $e_2 \ne 0$, and the angles are irrational by Proposition~\ref{prop:Lirr}.
\end{proof}

At $K = -1$, write $\vartheta^* = [0; c_1, \dots, c_{2n}] = P/Q$. The numerators $P'_k$ of its convergents have $P'_k \equiv k \pmod 2$
for $k < 2n$, as the digits $c_2, \dots, c_{2n-2}$ in even places are even, and $P = P'_{2n} = c_{2n}P'_{2n-1} + P'_{2n-2}$ is odd; so $q = 4Q$, $r = 2Q -
P$, and the congruence $Z/2 \equiv -r^3q/4 \pmod q$ with $r$ odd says that $Q \mid Z/2$ and $Z/(2Q)$ is odd, so that
\[ e_2 = -\frac{\gamma_2}{\gamma'(e^*)} = -\frac{Z}{48Q^3 \cdot 2Q} = -\frac{Z/(2Q)}{48Q^3} =: \frac{N_2}{48Q^3}, \qquad
N_2 \text{ odd} \]
($\gamma_2 = Z/(6(q/2)^3)$, $\gamma'(e^*) = q/2 = 2Q$).
The sign of $e_2$ is not constant on the class, so the lifts approach $G^*$ from either side: $e_2 =
\frac{45}{128}$ at $\vartheta^* = \frac12$ and $e_2 = -\frac{12473}{279936}$ at $\frac{17}{18} = [0; 1, 17]$.

\begin{corollary}[The limits of (ST) lift]\label{cor:STlift}
For every $j \ge 2$ the point $G^*_j = \frac12 - 1/(4j)$, the one-digit row $\vartheta^* = 1/j$ of the class at $K = -1$, lifts
by Theorem~\ref{thm:striplift}, with $Q = j$ and
\begin{equation}\label{eq:N2ST}
e_2 = \frac{(4j^2 - 1)(2j^2 + 1)}{48j^3}, \qquad N_2 = (4j^2 - 1)(2j^2 + 1).
\end{equation}
For large $m$ the angle that Theorem~\ref{thm:L} gives in panel $m$ is the root of \eqref{eq:ST}, so its fans are those of
Theorem~A(ST), and $G = G^*_j + \pi^2(4j^2 - 1)(2j^2 + 1)/(384j^3m^2) + O(m^{-3})$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:classcells}(2) at $K = -1$ the designated pair is the end $s = 0$ of the leg against the $A$-graze
$t_{\nu_0} = \pm1$, and in the bottom fan of Theorem~A(ST) that $A$-graze is the one at height $\eta_j$ \cite[Thm.~A(ST)]{FPA},
so \eqref{eq:ST}, which says $\eta_j = 0$, is the equation $\gamma = 0$ of the gluing pair. Its root in $(\pi/(2m+1), \pi/(2m))$
tends to $G^*_j$ \cite[Rem.~4.5(a)]{FPA}, so for large $m$ its $(e, \alpha)$ lies near $(e^*, 0)$ on $\gamma = 0$, where by (H4)
and the implicit function theorem the solutions are exactly the gluing curve $e(\alpha^2)$ of Theorem~\ref{thm:L}. So the root
solves $\alpha = \pi/(2m + e(\alpha^2))$, whose small solution is unique: it is the angle of Theorem~\ref{thm:L}. For $e_2$: with $\alpha = \pi/(2m + e)$ and $x := e + j - 1$,
$(2m - j + 1)\alpha = \pi - x\alpha$, so \eqref{eq:ST} reads $2\cos\alpha\,\sin(j\alpha)\sin(x\alpha) + \sin^2\alpha - 2\sin^2(j\alpha)
= 0$. Its coefficient of $\alpha^2$ is $2jx + 1 - 2j^2$, which vanishes at $e^* = 1 - 1/(2j)$; at $e = e^* + e_2\alpha^2$ its
coefficient of $\alpha^4$ is $2je_2 - jx - (j^3x + jx^3 + 1 - 2j^4)/3$ with $x$ taken at $e^*$, which vanishes at \eqref{eq:N2ST}; and $\kappa = \pi^2e_2/8$.
\end{proof}
At $j = 1$, $G^*_1 = \frac14$ is the corner $J = 1$, and \eqref{eq:N2ST} gives its $e_2 = \frac3{16}$ of
Corollary~\ref{cor:cornerslift}.

\begin{remark}[The angle equation on the class]\label{rem:glue}
The angle of Theorem~\ref{thm:striplift} in panel $m$ is the root of the equation $\gamma = 0$ of the gluing pair, and at every
point of the class \eqref{eq:rule} this equation is explicit at finite $\alpha$. By Lemma~\ref{lem:reversal} each end of a cell is
its reversal centre, $-2\cot\alpha$ times the imaginary part of an exponential sum over its hits in $z = e^{2i\alpha}$ and
$e^{i\varepsilon}$; in \cite{GLN} we show that the alternating sum of these sums over the cells is a product of $2 \times 2$
matrices read off the continued fraction of $\xi^*$. The same computation gives \eqref{eq:ST} and, at the corners, \eqref{eq:F}. As in
Theorem~\ref{thm:striplift}, the root is the angle of a lift only for $m$ large.
\end{remark}

\section{The converse}\label{sec:conv}

A beam \emph{meets $L_1$ $\ell$ times} if its step sequence has $\ell$ hits, the perpendicular return included. The converse of
Theorem~\ref{thm:L} needs one more fact about $P$, Lemma~\ref{lem:offsets}: a chord of small moment sweeps almost exactly half a
turn, so its step is close to $m$; over-steps $|\Delta| = m + 1$ occur, and Lemma~\ref{lem:chord} covers them
(Lemma~\ref{rem:overstep}).

By Lemma~\ref{lem:offsets}, a beam with at most $L$ hits, at $\alpha \le \pi/4$ in a panel with $\rho > 2L - 1$, has every $\delta_\nu \in [-4L,
1]$. So for $m \ge m_0(L)$ the step sequences available to the beams of a
finite partition with at most $L$ hits per beam lie in a finite set $\mathcal W_L$ (length at most $L$, signs $\pm$, $\delta \in
[-4L, 1]$), independent of $m$. A step sequence is realised on the set of launches where all its constraints hold, which is
an interval since every constraint is affine in $s$ (for over-steps by Lemma~\ref{rem:overstep}); so the fans of one partition
carry distinct step sequences.

\begin{theorem}\label{thm:conv}
Let $m_j \to \infty$, $\alpha_j \in (\pi/(2m_j + 2), \pi/(2m_j))$, $\alpha_j/\pi \notin \Q$, $n(\alpha_j) < \infty$, and suppose
every beam of $\alpha_j$ meets $L_1$ at most $L$ times, with $L$ independent of $j$. Put $G_j := \pi/(2\alpha_j) - m_j$. Then every
accumulation point $G^*$ of $(G_j)$ lies in $(0, 1)$ and is a finite point of $T_G$, and every subsequence $G_j \to G^*$ has a
further subsequence on which the step sequences of the fans form a constant list $D^1, \dots, D^N$ \textup{(}bottom to
top\textup{)} and the fan ends converge, $b_i(j) \to b^*_i$. The fans $i$ with $b^*_{i-1} < b^*_i$ are, in the limit, exactly
the cells of $T_G$ at $G^*$: the cell $(b^*_{i-1}, b^*_i)$ has the itinerary $D^i$, read through Proposition~\ref{prop:K}.
Consequently $G^* = p/q$ with $4 \mid q$, and $G^* < \frac12$.
\end{theorem}

\begin{proof}
(i) \emph{Finitely many shape lists.} For $m_j \ge m_0(L)$ every fan's step sequence is in $\mathcal W_L$, and the fans of one
partition carry distinct sequences; so the ordered list of a partition is one of finitely many. Pass to a subsequence with a
constant list $D^1, \dots, D^N$, convergent fan ends $0 = b_0(j) < \dots < b_N(j) = 1$, $b_i(j) \to b^*_i$, and $e_j := 2G_j \to
e^* \in [0, 2]$; we use Definition~\ref{def:calc} for $e \in [0, 2]$, where it makes sense as it stands.

(ii) \emph{The constraints converge.} For a sequence in $\mathcal W_L$, $\psi_\nu \equiv x_\nu\alpha \pmod{2\pi}$ with $x_\nu =
k_{1,\nu}e + k_{2,\nu}$ (Section~\ref{sec:calculus}), and $|x_\nu|$ is bounded on $\mathcal W_L \times [0, 2]$. So for $m$
large $\cos\psi_\nu = \cos(x_\nu\alpha) > 0$, and by Lemma~\ref{lem:reduction} $p_\nu(s)$ and the cleared offset constraint
$2\cos\psi_\nu \mp (p_\nu - p_{\nu-1})$ converge, uniformly for $s \in [0, 1]$, to the limit calculus's $p_\nu(s)$ and to $2 \mp
(p_\nu - p_{\nu-1}) = 2(1 \mp t'_\nu)$ at $e^*$. Each limit constraint ($s$, $1 - s$, $g_\nu p_{\nu-1}$, $1 \mp t'_\nu$) is affine in
$s$ with slope $\pm1$.

(iii) \emph{Strict inside.} Fix $i$ with $b^*_{i-1} < b^*_i$. For $s$ in the open interval and $j$ large, $s$ lies in fan $i$ of
$\alpha_j$, so every constraint of $D^i$ is positive there; in the limit they are non-negative on $(b^*_{i-1}, b^*_i)$, hence on
its closure, and an affine function of nonzero slope that is non-negative on a closed interval is positive on its interior. So
on $(b^*_{i-1}, b^*_i)$ the limit calculus at $e^*$ takes exactly the steps of $D^i$: $g = \sgn p$ strictly, and $\delta$ is the
unique integer with $|t'| < 1$.

(iv) \emph{Closure transfers.} At $\alpha_j$ the hit $\nu$ of $D^i$ is perpendicular if and only if $x_\nu(e_j)\alpha_j \in
2\pi\Z$, i.e., as $x$ is bounded and $\alpha_j$ small, if and only if $x_\nu(e_j) = 0$. At an intermediate hit $x_\nu(e_j) \ne
0$, so $(k_{1,\nu}, k_{2,\nu}) \ne (0, 0)$. At the last hit $x_\ell(e_j) = 0$; if $k_{1,\ell} \ne 0$ then $e_j = -k_{2,\ell}/k_{1,\ell} \in
\Q$ and $\alpha_j/\pi = 1/(2m_j + e_j) \in \Q$, which is excluded; so $k_{1,\ell} = k_{2,\ell} = 0$. Hence the limit trajectory
from every $s \in (b^*_{i-1}, b^*_i)$ closes first at hit $\ell(D^i)$, and the open interval lies in one cell of the limit
calculus at $e^*$.

(v) \emph{$e^* \notin \{0, 2\}$.} There $k_1e + k_2 \in 2\Z$ for every state, and by induction $p_\nu = (-1)^\nu s$: if $p = \pm
s$ then $t' = \mp s + 2l$ with $l \in \Z$, and $|t'| < 1$ forces $l = 0$, so $p' = \mp s$. The signs alternate, $k_1$ runs $0,
1, -2, 3, \dots$, $|k_{1,\nu}| = \nu$, and no launch ever closes. But the $b^*_i$ tile $[0, 1]$, so some interval has positive length
and closes by (iv), a contradiction. So $e^* \in (0, 2)$.

(vi) \emph{Finite point, and the cells.} By (iii) and (iv) finitely many intervals, each inside one cell, cover $(0, 1)$ up to
the finitely many $b^*_i$; by Proposition~\ref{prop:K}, $G^* = e^*/2$ is a finite point of $T_G$. A cell is an interval with one
itinerary and the $D^i$ are distinct, so each cell is exactly one $(b^*_{i-1}, b^*_i)$. Finally $4 \mid q$ and $G^* < \frac12$
by \cite[Thm.~1]{TGI}.
\end{proof}

The hypothesis of bounded hits is the natural one: by Lemma~\ref{lem:offsets} it is equivalent, for $m$ large, to bounded
$|\delta|$ and bounded length, i.e.\ to $O(m)$ reflections per beam (each step has $|\Delta| \le m + 1$, and conversely
$|\Delta_\nu| > m - 4\nu + 1$).

\begin{corollary}\label{cor:conv}
Let $F_L$ be the set of finite points of $T_G$ all of whose cells have at most $L$ hits. Then $F_L$ is finite, and for every
$\eta > 0$ there is $M(L, \eta)$ such that every $\alpha$ in a panel $m \ge M$, $\alpha/\pi \notin \Q$, whose finite partition
has all its beams with at most $L$ hits, has $|G - G^*| < \eta$ for some $G^* \in F_L$. If $\mathcal A_L$ is the set of
accumulation points of such $G$ as $m \to \infty$, then $F_L^{\mathrm{nd}} \subseteq \mathcal A_L \subseteq F_L$, where
$F_L^{\mathrm{nd}}$ is the set of non-degenerate points of $F_L$ at which the first case of Proposition~\ref{prop:Lirr}
holds; it contains every non-degenerate point of $F_L$ with $e_2 \ne 0$.
\end{corollary}
The proof is by contradiction and gives no value of $M(L, \eta)$: an effective $M$ would need a rate for the convergence of
the constraints in Theorem~\ref{thm:conv}, uniform over the finitely many shape lists with at most $L$ hits, which the
compactness argument does not give. The set $F_L$ itself is computable; it is listed for $L \le 20$ below.

\begin{proof}
A cell with at most $L$ hits has, by the limit form of Lemma~\ref{lem:offsets} ($|p_\nu| < 2\nu + 1$ and $|t'| < 1$, so $|k_1e
+ k_2|$ is bounded), an itinerary from a finite set; fix a list of itineraries. The set of $e$ at which it is the leg partition
is cut out by finitely many affine conditions in $e$ on the lines $s = Ae + C$ that bound the cells \cite[Prop.~0]{TGI}, so it
is a finite union of points and intervals; every point of it is a finite point of $T_G$, hence rational \cite[Thm.~1]{TGI}, so
it contains no interval. So $F_L$ is finite. If the approximation failed, a sequence $m_j \to
\infty$ would stay $\eta$ away from $F_L$, and a limit point would lie in $F_L$ by Theorem~\ref{thm:conv}, its cells being among
the $D^i$. The last inclusion is Theorem~\ref{thm:conv}; the first is Theorem~\ref{thm:L} with Proposition~\ref{prop:Lirr}.
\end{proof}

What the converse leaves open is the gap between $F_L^{\mathrm{nd}}$ and $F_L$: the degenerate finite points that do not lift
at first order (Section~\ref{sec:near}) are not excluded from $\mathcal A_L$ by it; nor are the non-degenerate points at
which the second case of Proposition~\ref{prop:Lirr} holds, whose lift is at the rational angles $\pi/(2(m + G^*))$ (the
gluing curve is then constant, so $e_2 = 0$, and no non-degenerate point with $e_2 = 0$ is known, Section~\ref{sec:near}); and
the theorem allows fans of $\alpha_j$
that shrink to points, which the lift never produces. Such fans do occur with boundedly many hits: the four-beam family of
\cite[Prop.~4.6]{FPA} has beams with $2$ and $8$ hits, its lower fan has width tending to $0$, and its angles converge to
$G^* = \frac14$ \cite[Rem.~4.7]{FPA}, where the upper fan converges to the single cell of $T_G$ (Figure~\ref{fig:fourbeam}). Which finite points of $T_G$
are limits of finite partitions with collapsing fans we do not know.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_fourbeam.pdf}
\caption{The four-beam family of \cite[Prop.~4.6]{FPA}, in the gap of Corollary~\ref{cor:conv}. (a) The leg in panels $m = 3,
\dots, 12, 16, 20, 30, 60$: the upper fan (steps $(m, m)$, $2$ hits) and the lower fan (steps $(m, m-1, (m-2)^4, m-1, m)$, $8$
hits), whose width is about $0.81/m^2$; at $1/m = 0$, the single cell of $T_G$ at $G = \frac14$. (b) The angles: $G(m) \to \frac14$,
with $(G(m) - \frac14)m^2 \approx 0.43$.}
\label{fig:fourbeam}
\end{figure}

\emph{The sets $F_L$ for small $L$.} In the atlas of $T_G$ \cite[Prop.~0]{TGI} the launches with one itinerary closing within $L$
hits form convex polygons in the $(e, s)$ plane with rational vertices and no vertical edges, so $F_L$ is the set of $e$, necessarily
vertex abscissae, at which their sections cover the leg. An exact computation of this kind gives, for $L \le 20$ (all cells have an
even number of hits, so $F_{2k+1} = F_{2k}$):
\begin{gather*}
F_2 = \{\tfrac14\}, \quad F_4 = F_2 \cup \{\tfrac1{12}\}, \quad F_6 = F_4 \cup \{\tfrac1{24}, \tfrac5{24}, \tfrac38\}, \quad
F_8 = F_6 \cup \{\tfrac1{40}\}, \\
F_{10} = F_8 \cup \{\tfrac1{60}, \tfrac5{64}, \tfrac3{16}, \tfrac5{12}\}, \quad F_{12} = F_{10} \cup \{\tfrac1{84}, \tfrac{13}{64}\}, \\
F_{14} = F_{12} \cup \{\tfrac1{112}, \tfrac1{16}, \tfrac{17}{72}, \tfrac7{24}, \tfrac7{16}\}, \quad
F_{16} = F_{14} \cup \{\tfrac1{144}, \tfrac5{128}, \tfrac{13}{60}, \tfrac{19}{56}\}, \\
F_{18} = F_{16} \cup \{\tfrac1{180}, \tfrac3{32}, \tfrac5{28}, \tfrac{27}{76}, \tfrac9{20}\}, \quad
F_{20} = F_{18} \cup \{\tfrac1{220}, \tfrac{25}{108}\}.
\end{gather*}
The corners $1/(2J(J+1))$ enter at $L = 2J$ and the (ST) limits $\frac12 - 1/(4j)$ at $L = 4j - 2$. Every point of $F_{20}$
except $\frac5{28}$ (cells with $2$, $14$ and $18$ hits) is non-degenerate with $e_2 \ne 0$ (an exact computation; $\frac{13}{64}$,
$\frac{19}{56}$ and $\frac{27}{76}$ have steps of size $m + 1$). Granted these computations, $\mathcal A_L = F_L$ for every $L \le 17$,
and the gap of Corollary~\ref{cor:conv} first appears at $L = 18$, at $\frac5{28}$ (Section~\ref{sec:near}). In particular the
four-beam family, with $2$ and $8$ hits, accumulates at a point of $F_8$, all six of which lift.

\section{Near finite points of the limit}\label{sec:near}
The census of \cite[\S5]{FPA}, of the finite partitions with at most six beams, also tests Theorem~\ref{thm:L}: $\frac7{24}$ is a point of the class
(Theorem~\ref{thm:striplift}), and $\frac5{24}$, $\frac3{16}$, $\frac1{16}$ are non-degenerate finite points of $T_G$ (an exact
computation, Appendix~\ref{app:computer}); the shapes of the four census families that realise them are
finite at every $m$ we tested (up to $m = 29$, $29$, $25$ and $19$ respectively). At the root of the gluing equation, which
needs no tracing and was computed for $m$ between $25$ and $80$, $(G - G^*)m^2$ approaches the values $\kappa = \pi^2 e_2/8$ of
Theorem~\ref{thm:L} computed for these shapes ($-0.0596$, $-0.218$, $0.152$, $0.0428$, against $-0.059$, $-0.217$, $0.149$,
$0.0427$).

\emph{On the class.} Among $307$
points of the class with $q \le 1200$ and $0 \le K \le 5$, $e_2$ is negative at $13$, all on the row $\xi = [5; 1, a, 2]$ with
$a$ large. The conclusion of Theorem~\ref{thm:striplift} was also confirmed numerically, by second differences of the cell ends
in $e$, at several hundred points of the class with $-1 \le K \le 5$; none of this is part of a proof.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_paramline.pdf}
\caption{The parameter line, in the coordinate $\xi = 1/(2G)$. (a) The part $1 < \xi < 2$ of scale $-1$, i.e.\ $G \in (\frac14,
\frac12)$, which is its bottom strip; no finite point lies above $\frac12$. (b) Scales $K = 0, \dots, 3$, with their bottom strips $(K+2)(K+3) - 1 < \xi < (K+2)(K+3)$ shaded. Bottom lane: the points of
the class \eqref{eq:rule} with denominator at most $120$, all on bottom strips (Theorem~\ref{thm:striplift}). Middle lane: the
limits of the families of Theorem~A, the root of \eqref{eq:ST} at $\xi = [1; 2j - 1]$, the roots of \eqref{eq:F} at the corners
$\xi = J(J + 1)$, and the four-beam family at $G = \frac14$. Top lane: the in-range finite points of $T_G$ with denominator at most
$60$, by what is known about their lifts (this section), and the five that are not in range, of which four lift; where points
crowd, the lane is spread over three rows.}
\label{fig:paramline}
\end{figure}

Table~\ref{tab:q60} lists the $42$ finite points of $T_G$ with denominator at most $60$ (Figure~\ref{fig:paramline}): the
$37$ in range, and five in $(\frac14, \frac12)$ whose cells take steps of size $m + 1$. Of the $34$ non-degenerate points,
$26$ are proved non-degenerate with $e_2 \ne 0$ by this paper (the five corners, the fourteen (ST) points and seven other points
of the class), so these $26$ lift by Theorem~\ref{thm:L} at irrational angles; at the other eight ($\frac1{16}$, $\frac3{16}$,
$\frac5{24}$, $\frac{13}{60}$ and the four with steps of size $m + 1$), and for the degenerate points, non-degeneracy and $e_2$ are
exact computations, granted which all $34$ lift.
No finite point of $T_G$ with $e_2 = 0$ is known: $e_2 \ne 0$ on the whole class
(Theorem~\ref{thm:striplift}), at these $34$ points, on $F_{20}$ (Section~\ref{sec:conv}) and at the non-degenerate points of the
upper strip below. So on these denominators the gap of Corollary~\ref{cor:conv} between $F_L^{\mathrm{nd}}$ and $F_L$ consists of
the eight degenerate points, all below $\frac14$ except $\frac{13}{32}$. At $\frac7{32}$ and $\frac3{40}$ the own shape is finite
in every panel we tested; at the five points marked G a gap of long beams opens next to the junction at the root of their own
shape, in each of the six panels tested for each point, so, in the panels we tested, not every finite point of $T_G$ lifts with
its own shape. At these five the gluing is not a single transversal pair: three have two cells with a doubly tight end, and two
have one cell with four tight constraints at each end. At $\frac{13}{32}$ the gluing cell has an $A$-graze and two $O$-grazes
tight at each end; with the $O$-graze that (H3) puts into the designated pair, the third has a negative coefficient of
$\alpha^2$ ($-\frac{19769}{10240}$), so (H5) fails.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{lllll@{\qquad}lllll}
$G^*$ & $\ell_{\max}$ & & $e_2$ & by & $G^*$ & $\ell_{\max}$ & & $e_2$ & by \\ \hline
$\frac{1}{60}$ & 10 & L & $0.0112$ & 4.10 & $\frac{7}{24}$ & 14 & L & $0.1234$ & 5.2 \\
$\frac{1}{40}$ & 8 & L & $0.01688$ & 4.10 & $\frac{13}{44}$ & 34 & L & $0.1346$ & 5.2 \\
$\frac{1}{24}$ & 6 & L & $0.02836$ & 4.10 & $\frac{19}{56}$ & 16 & L$^+$ & $0.004907$ &  \\
$\frac{1}{16}$ & 14 & L5 & $0.03467$ &  & $\frac{19}{52}$ & 30 & L$^+$ & $-0.08387$ &  \\
$\frac{3}{40}$ & 38 & F & --- &  & $\frac{3}{8}$ & 6 & L & $0.3516$ & 5.3 \\
$\frac{1}{12}$ & 4 & L & $0.05787$ & 4.10 & $\frac{17}{44}$ & 26 & L & $0.327$ & 5.2 \\
$\frac{3}{32}$ & 18 & L & $0.07077$ & 5.2 & $\frac{13}{32}$ & 34 & D$^+$ & --- &  \\
$\frac{5}{52}$ & 38 & L & $0.07892$ & 5.2 & $\frac{5}{12}$ & 10 & L & $0.5131$ & 5.3 \\
$\frac{9}{52}$ & 34 & G & --- &  & $\frac{19}{44}$ & 30 & L$^+$ & $0.2073$ &  \\
$\frac{7}{40}$ & 26 & G & --- &  & $\frac{7}{16}$ & 14 & L & $0.6768$ & 5.3 \\
$\frac{5}{28}$ & 18 & G & --- &  & $\frac{9}{20}$ & 18 & L & $0.8415$ & 5.3 \\
$\frac{3}{16}$ & 10 & L5 & $-0.1768$ &  & $\frac{11}{24}$ & 22 & L & $1.007$ & 5.3 \\
$\frac{5}{24}$ & 6 & L & $-0.04832$ &  & $\frac{13}{28}$ & 26 & L & $1.173$ & 5.3 \\
$\frac{11}{52}$ & 74 & G & --- &  & $\frac{15}{32}$ & 30 & L & $1.339$ & 5.3 \\
$\frac{13}{60}$ & 16 & L & $0.01082$ &  & $\frac{17}{36}$ & 34 & L & $1.505$ & 5.3 \\
$\frac{7}{32}$ & 26 & F & --- &  & $\frac{19}{40}$ & 38 & L & $1.671$ & 5.3 \\
$\frac{9}{40}$ & 62 & G & --- &  & $\frac{21}{44}$ & 42 & L & $1.837$ & 5.3 \\
$\frac{1}{4}$ & 2 & L & $0.1875$ & 4.10 & $\frac{23}{48}$ & 46 & L & $2.003$ & 5.3 \\
$\frac{15}{56}$ & 30 & L & $0.002665$ & 5.2 & $\frac{25}{52}$ & 50 & L & $2.17$ & 5.3 \\
$\frac{11}{40}$ & 22 & L & $0.05481$ & 5.2 & $\frac{27}{56}$ & 54 & L & $2.336$ & 5.3 \\
$\frac{15}{52}$ & 30 & L$^+$ & $0.09605$ &  & $\frac{29}{60}$ & 58 & L & $2.503$ & 5.3 \\
\end{tabular}
\caption{The finite points of $T_G$ with denominator at most $60$: $\ell_{\max}$ is the largest number of hits of a cell, and $e_2$
is rounded (exact values in the deposited data). L: non-degenerate with every inequality strict; L5: non-degenerate through (H5);
L$^+$: non-degenerate, with steps of size $m + 1$; all of these lift by Theorem~\ref{thm:L}. F: degenerate, own shape finite in
every panel tested; G: degenerate, a gap of long beams in every panel tested; D$^+$: steps of size $m + 1$, degenerate ((H5)
fails). Column ``by'': the result that proves non-degeneracy and $e_2 \ne 0$ (4.10: Corollary~\ref{cor:cornerslift}; 5.3:
Corollary~\ref{cor:STlift}; 5.2: Theorem~\ref{thm:striplift}); blank: an exact computation.}
\label{tab:q60}
\end{table}

\begin{remark}[The gap at $\frac5{28}$]\label{rem:gap528}
At $\frac5{28}$ the gap is the first-order mismatch of the two gluings (Figure~\ref{fig:kink}(b)): at the best angle of panel $m$ the three cells leave
uncovered a set of launches of measure $\frac{6705}{5488}\alpha^2$ to first order (an exact computation: the first-order data
at the cell ends give the mismatch as a function of $(e - e^*)/\alpha^2$, least at $-\frac{29325}{76832}$; the exact gap,
computed for $m \le 40$, agrees), and with $e$
at the value the other gluing needs, the beams next to the middle cell follow a limit itinerary that never closes, so their numbers
of hits are unbounded.
\end{remark}

Outside the bottom strips some finite points of $T_G$ also lift: of the nine with
denominator at most $240$ in the upper strip of scale $1$ ($6 < \xi < 9$), five are non-degenerate with $\kappa \ne 0$ (an exact computation).

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item\label{op:explicit} \emph{Explicit lifts.} Theorem~\ref{thm:striplift} lifts every point of the class \eqref{eq:rule} for
$m \ge M(G^*)$, and Proposition~\ref{prop:Leff} bounds $M(G^*)$ point by point, by a bound that grows with the point.
Theorem~A(ST) holds at every $m \ge \max(2, j + 1)$ \cite{FPA}, but only for the points $\xi = [1; 2j - 1]$. Numerically, at every point of the
class that we tested the lift holds from the first panel the step sizes allow, $m = 1 - \min\delta$ (Remark~\ref{rem:Leff}). Is
that always so? (On the class the candidate angle is explicit, the root of the equation of Remark~\ref{rem:glue}.) Are there explicit families, valid at every $m$, over other rows of \eqref{eq:rule}? Is $M$ uniform on the
class of a fixed scale?
\item \emph{Finite $m$.} Is every perpendicularly returning beam of a finite partition palindromic at every $m$, not only in the
limit \cite[Prop.~0]{TGI}? We found no exception among about $250$ perpendicularly returning fans at random angles in $18$
panels, while a launch not at rest gives non-palindromic beams at once.
\item \emph{The gap in the correspondence.} Which degenerate finite points of $T_G$ are limits of finite partitions with
boundedly many hits (Corollary~\ref{cor:conv}), and with which shapes? Which of them are limits with fans that shrink to points, as $\frac14$
is (Section~\ref{sec:conv})? Is there a non-degenerate finite point whose lift is at the rational angles $\pi/(2(m + G^*))$, i.e.\ whose gluing curve
is constant? Such a point has $e_2 = 0$, and none with $e_2 = 0$ is known. $T_G$ has no finite points above $\frac12$; are there finite
partitions with $G > \frac12$ in every panel, necessarily with unboundedly many hits?
\end{enumerate}
\appendix
\section{Computations}\label{app:computer}

The computations reported in this paper are not used in any proof; this appendix describes the two main ones, and the manifest
of the deposit names the program behind each statement marked \emph{exact computation}. \emph{Code availability.} The programs and their outputs are deposited at
\url{https://github.com/josh-boorstein/billiards}, directory \texttt{irrational\_beams/}, whose manifest maps each one to the
statement it supports; \texttt{run\_all.py} reruns them and checks every record against the figures printed here. The version
used here is release v1.10, archived at Zenodo as \href{https://doi.org/10.5281/zenodo.25165753}{doi:10.5281/zenodo.25165753}.

\emph{Theorem~\ref{thm:L} at small denominators.} At the twelve finite points of $T_G$ with denominator at most $24$
($\frac5{24}$, $\frac3{16}$, $\frac1{16}$, $\frac7{24}$, (F) at $J = 1, 2, 3$ and (ST) at $j = 2, \dots, 6$; all but the first three
are proved non-degenerate with $e_2 \ne 0$ by Corollaries~\ref{cor:cornerslift} and~\ref{cor:STlift} and
Theorem~\ref{thm:striplift}, which this computation checks) the limit calculus at
$e^*$ is run in exact rational arithmetic: the cells are computed, shown to tile $(0, 1)$, and every constraint is evaluated at
both ends of every cell, which gives (H1)--(H3) and the strict part of (H5); the gluing pair gives $\gamma(e)$ in closed form,
hence (H4). At $\frac3{16}$ and $\frac1{16}$ the gluing cell has three tight constraints at each end; the designated pair is an
$O$-graze and the $A$-graze at hit $10$, resp.\ $14$ ($\gamma'(e^*) = -24$, resp.\ $-40$), and the third constraint is slack at
order $\alpha^2$ (coefficient $\frac{73}{512}$, resp.\ $\frac{23}{512}$). The coefficient $e_2$ is computed symbolically from the
expansions of Section~\ref{sec:calculus}; all twelve are nonzero.

\emph{Effective thresholds} (Proposition~\ref{prop:Leff}, Remark~\ref{rem:Leff}; the notation $\mathsf W_x$, $\mathsf C_x$
and conditions (a)--(d) are those of Appendix~\ref{app:Leff}). The code proceeds as follows.
\begin{itemize}
\item It builds the cleared constraints of each shape as exact combinations of $1$, $\mathsf W_x$ and $\mathsf C_x$, with rational
coefficients and $x$ linear in $e$ with integer coefficients.
\item It evaluates them at the cell ends and tests (a)--(d) in rational arithmetic, with $\mathsf r \in \{\frac12, \frac14, \dots,
\frac1{64}\}$ capped at $\min(e^*, 2 - e^*)/2$.
\item It checks that the constraints it omits in (c) are exactly those named there: one per non-gluing end, the designated pair,
and its reversal image.
\end{itemize}
As a control, the remainder bounds were compared with the exact values, at $50$ digits and at the true gluing root, in the panels
$M_{\mathrm{eff}}, M_{\mathrm{eff}} + 4, \dots, M_{\mathrm{eff}} + 40$ and at $m = 1000$. None was exceeded.

\section{Proof of Proposition~\ref{prop:Leff}}\label{app:Leff}

\begin{proof}[Proof of Proposition~\ref{prop:Leff}]
\emph{Cleared form.} Multiply the constraint $|t_\nu| < 1$ by $2\cos\psi_\nu$, which is positive under (a) below. By
\eqref{eq:recursion} and Lemma~\ref{lem:reduction} the constraints of a shape become $s$, $1 - s$, $g_\nu p_{\nu-1}$ and
$2\cos\psi_\nu \mp (p_\nu - p_{\nu-1})$, where $p_\nu = -p_{\nu-1} + \mathsf W_{x_\nu}$ and $\cos\psi_\nu = \mathsf C_{x_\nu}$, with
\[ \mathsf W_x(\alpha) := 2\cot\alpha\,\sin(x\alpha), \qquad \mathsf C_x(\alpha) := \cos(x\alpha), \qquad x_\nu := k_{1,\nu}e + k_{2,\nu}. \]
Each is affine in $s$ with slope in $\{0, \pm1, \pm2\}$, independent of $(e, \alpha)$. Hence the following are combinations, with
coefficients in $\frac12\Z$, of $1$ and finitely many $\mathsf W_x$, $\mathsf C_x$: the end of a cell (the zero of the constraint
tight there, or $0$ or $1$), the value of any constraint at a cell end, and the difference $\gamma$ of the launch heights at which
the two designated constraints of (H2) are tight.

\emph{Remainders.} For $0 < \alpha \le \pi/2$ and $|x\alpha| < \pi/2$,
\begin{gather*} \mathsf W_x = 2x - \bigl(\tfrac23x + \tfrac13x^3\bigr)\alpha^2 + R_W, \qquad \mathsf C_x = 1 - \tfrac12x^2\alpha^2 + R_C, \\
|R_W| \le 2|x|\Bigl(\frac{x^2}{18} + \frac{x^4}{120} + \frac{1}{45(1 - \alpha^2/9)}\Bigr)\alpha^4, \qquad |R_C| \le
\tfrac1{24}x^4\alpha^4. \end{gather*}
The second bound is that of an alternating series. For the first write $\mathsf W_x = 2x\,\operatorname{sinc}(y)\,\mathsf C(\alpha)$, $y = x\alpha$, with $\operatorname{sinc}(y)
= \sin y/y = 1 - y^2/6 + r_S$, $0 \le r_S \le y^4/120$, and $\mathsf C(\alpha) = \alpha\cot\alpha = 1 - 2\sum_{k \ge 1}\sum_{n \ge
1}(\alpha/k\pi)^{2n} = 1 - \alpha^2/3 - r_C$, where $0 \le r_C = 2\sum_k(\alpha/k\pi)^4/(1 - (\alpha/k\pi)^2) \le
\alpha^4/(45(1 - \alpha^2/\pi^2))$, by $\sum_k k^{-4} = \pi^4/90$, and $\pi^2 > 9$. Then $R_W = 2x\bigl(x^2\alpha^4/18 + r_S\mathsf C -
(1 - y^2/6)r_C\bigr)$ with $0 \le \mathsf C \le 1$ and $0 \le 1 - y^2/6 \le 1$.

So every combination $v$ above is $v = v_0(e) + \alpha^2v_2(e) + R_v$, with $v_0$ affine in $e$ (slope $v_0'$), $v_2$ a
polynomial, and $|R_v| \le \mathsf B_v\alpha^4$ for $|e - e^*| \le \mathsf r$. Here $\mathsf B_v$ is the sum of the bounds above,
weighted by the absolute values of the coefficients, with $|x|$ replaced by its maximum over $|e - e^*| \le \mathsf r$. Let
$\mathsf L_v$ be the corresponding bound for $|v_2'|$ there, from $|\frac{d}{de}(\frac23x + \frac13x^3)| = |k_1|(\frac23 +
x^2)$ and $|\frac{d}{de}\frac12x^2| = |k_1x|$, and let $\mathsf X$ be the maximum of $|x|$ there over all hits of all shapes.

\emph{The gluing root.} By (H2) $\gamma_0(e^*) = 0$, and by (H4) $\gamma' := \gamma_0' \ne 0$; $e_2 = -\gamma_2(e^*)/\gamma'$ as in
Section~\ref{sec:lift}. Put $\Gamma := |\gamma_2(e^*)| + \mathsf L_\gamma\mathsf r$. Fix $m$ and let $\alpha(e) := \pi/(2m + e)$ for $|e - e^*| \le
\mathsf r$, so that $\alpha(e) < \alpha_+$. Then $|\gamma(e, \alpha(e)) - \gamma'(e - e^*)| \le \alpha_+^2(\Gamma +
\alpha_+^2\mathsf B_\gamma)$. So if
\[ \textup{(b)} \qquad \mathsf h := \alpha_+^2(\Gamma + \alpha_+^2\mathsf B_\gamma)/|\gamma'| < \mathsf r, \]
then $e \mapsto \gamma(e, \alpha(e))$ changes sign on $[e^* - \mathsf h, e^* + \mathsf h]$ and has a zero $e$ there. At it
$\gamma'(e - e^*) = -\alpha^2\gamma_2(e) - R_\gamma$, so $|e - e^*| \le \alpha^2(\Gamma + \alpha_+^2\mathsf B_\gamma)/|\gamma'|$.
Also $\gamma'(e - e^* - e_2\alpha^2) = -\alpha^2(\gamma_2(e) - \gamma_2(e^*)) - R_\gamma$, which gives the bound of the
proposition with $\mathsf E := (\mathsf L_\gamma(\Gamma + \alpha_+^2\mathsf B_\gamma)/|\gamma'| + \mathsf B_\gamma)/|\gamma'|$.
For every combination $v$ put $v^{(0)} := v_0(e^*)$ and $v^{(2)} := v_2(e^*) + v_0'e_2$. Then
\[ |v - v^{(0)} - v^{(2)}\alpha^2| \le \mathsf D_v\alpha^4, \qquad \mathsf D_v := |v_0'|\mathsf E + \mathsf L_v(\Gamma +
\alpha_+^2\mathsf B_\gamma)/|\gamma'| + \mathsf B_v. \]

\emph{The inequalities}, at $u := \alpha_+^2$, are (b) and the following three.
\begin{itemize}
\item[(a)] $\alpha_+ \le 3/(2\mathsf X)$.
\item[(c)] $v^{(0)} + v^{(2)}u - \mathsf D_vu^2 > 0$, for $v$ the value of each constraint at each end of its cell. Excepted
are the constraint that defines the end, and those that vanish there identically in $(e, \alpha)$ by the proof of
Theorem~\ref{thm:L}: the shared junctions of (H3), the designated pair, and its image under Lemma~\ref{lem:reversal} at the
far end of the gluing cell.
\item[(d)] $\mathsf h\,|k_{1,\nu}| < |x_\nu(e^*)|$ at every hit $\nu$ before the last of every shape.
\end{itemize}
By (H5), $v^{(0)} \ge 0$, and $v^{(0)} = 0$ forces $v^{(2)} > 0$.

\emph{Conclusion.} The quantities $\mathsf B$, $\Gamma$, $\mathsf E$, $\mathsf D_v$ and $\mathsf h$ increase with $\alpha_+$, and
$\alpha_+(m)$ decreases in $m$. So (a)--(d) at $m$ give (a)--(d) at every $m' \ge m$. At such an $m'$:
\begin{itemize}
\item (a) gives $|x\alpha| \le 3/2 < \pi/2$ and $\cos\psi_\nu > 0$ at every hit, so the remainder bounds apply;
\item (b) gives the gluing root $e$, and with (d), $|x_\nu(e)| \ge |x_\nu(e^*)| - |k_{1,\nu}|\mathsf h > 0$ at every hit before the
last, so by (a), $\psi_\nu \equiv x_\nu(e)\alpha \not\equiv 0 \pmod{2\pi}$ there: no such hit is perpendicular;
\item for the true $\alpha \le \alpha_+$, each $v$ is at least $\underline v(\alpha^2)$, where $\underline v(u') := v^{(0)} + v^{(2)}u' - \mathsf
D_vu'^2$ with $\mathsf D_v$ taken at $\alpha_+$. This $\underline v$ is concave with $\underline v(0) \ge 0$ and, by (c), $\underline v(u) > 0$, so it is positive
on $(0, u]$.
\end{itemize}
So every constraint is strict on every open cell, and the proof of Theorem~\ref{thm:L} concludes as before, with $m' + \delta
\ge 1$ for Lemma~\ref{lem:chord} and $m' \ge 2$ for Lemma~\ref{rem:overstep}. Replacing $\pi$ by $\frac{22}{7} > \pi$ in $\alpha_+$, and using $\pi^2 > 9$, makes every
quantity rational.
\end{proof}

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The exact computations and the floating-point measurements
(the sets $F_L$ of Section~\ref{sec:conv}, Section~\ref{sec:near}, Appendix~\ref{app:computer}) are done by the code deposited with the paper and enter
no proof. The author takes responsibility for its content.

\end{document}